\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs,pict2e}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A threshold for bilinear divisor sums on quadratic values},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf 1}

\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}

\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cW}{\mathcal W}

\newcommand{\cD}{\mathcal D}
\newcommand{\cB}{\mathcal B}
\newcommand{\cA}{\mathcal A}

\newcommand{\cT}{\mathcal T}

\newcommand{\ov}{\overline}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\lcm}{lcm}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cN}{\mathcal N}

\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}

\newcommand{\cV}{\mathcal V}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\br}[2]{[#1,#2]_Q}
\newcommand{\av}{\operatorname{av}}

\makeatletter
\renewcommand*\l@section{\vskip3.1pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries A threshold for bilinear divisor sums\\[3pt]
on quadratic values\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $F$ be a fixed integral quadratic polynomial with nonsquare
discriminant and positive leading coefficient. For each product
$md$ count the integers $X<n\le 2X$ for which $md$ divides $F(n)$,
and subtract the prediction from complete residue classes.
Sum the differences against two arbitrary sequences of modulus
at most one, one on $m$ and the other on $d$.
With $m,d\le X$ and $md\le X\exp((\log X)^\delta)$, the largest
absolute sum is $o(X)$ up to and including a critical exponent
$\delta_c=0.19526686\ldots$. Above $\delta_c$ its ratio to $X$
tends to infinity. We give its order of magnitude across two regimes and determine how the threshold moves if both individual
limits are reduced by a small power of $\log X$.

The lower bound uses one sign for many divisors of the same
quadratic value. The upper bound near the two individual limits
uses a variance bound for functions of the prime divisors
observed along a progression. The bound also applies after
truncating the divisor count. Away from the limits
we allow a separate coefficient on each root. There we use
a change of variables of Xiyu Hu and cancellation in a fourth
moment under translation of one column of a unimodular matrix.
\end{abstract}
\tableofcontents
\clearpage
\section{How far can one sum over products of divisors?}\label{sec:question}

The equality
\[
             7093^2+1=2669\cdot18850,\qquad
                  18850=2\cdot 5^2\cdot13\cdot29
\]
gives four contributions to one row of a divisor sum. Set $X=4562$,
$m=2669$ and take $d$ to be $29$ times any divisor of $5\cdot13$.
Here is the whole count in those four columns.
\[
\begin{array}{c@{\qquad}rrrr}
 \toprule
 n\in(X,2X]&29&145&377&1885\\ \midrule
 6252&1&1&0&0\\
 6566&1&0&0&0\\
 6779&0&0&0&0\\
 7093&1&1&1&1\\
 8921&0&0&0&0\\ \bottomrule
\end{array}
\]
The five integers listed are all those for which $m\mid n^2+1$.
An entry is one if $md\mid n^2+1$. The sum is seven. The prediction
from counting roots modulo $md$, summed over the four columns, is
\[
    \frac{4562}{2669}\frac{8}{29}
                 \left(1+\frac25\right)\left(1+\frac2{13}\right)<1.
\]
We can give all four columns the same sign by choosing just one
sign at the prime $29$. This rule can be used in every row.
Our lower bound will require many rows with an unusually large group
of columns, even after subtracting the prediction. The upper bound
will have to account for the times at which distinct roots in
one row give such groups.

\subsect{The sum}
Throughout, $F(n)=an^2+bn+c$ is fixed, with integer coefficients,
$a>0$ and $\Delta=b^2-4ac$ nonsquare. Let $X$ tend to infinity,
$I=(X,2X]$, $X_I=\#(I\cap\Z)$, $L=\log X$ and $\ell=\log L$.
All logarithms are natural. Put
\begin{align*}
 \rho(k)&=\#\{z\bmod k:F(z)\equiv0\bmod k\},\\
 E(k)&=\#\{n\in I\cap\Z:k\mid F(n)\}-X_I\rho(k)/k .
\end{align*}
For $Y>0$ and $B\ge0$ define
\begin{equation}\label{eq:N}
 \cN(Y,B)=\frac1X
       \sup_{|\alpha|,|\beta|\le1}
       \left|\sum_{\substack{m,d\le Y\\md\le Xe^B}}
                       \alpha_m\beta_d E(md)\right|.
\end{equation}
The indices are positive integers. The supremum allows two complex
sequences depending on all parameters. The pair $(m,d)$ need not
be coprime. A point satisfying the divisibility test is counted
with the same coefficient for all roots of $F$ modulo $md$.

Write $r=\log 2$. For $0\le t\le 1$ put
\begin{equation}\label{eq:threshold}
 \delta_c(t)=\max_{1\le u\le2}
          \frac{u(1-2^{1/u-1})+t(u-1)}{2^u-1}.
\end{equation}

\begin{thm}\label{th:threshold}
Let $0\le t\le7/500$, $\delta>0$ be fixed and set $Y=XL^{-t}$.
Then
\[
     \cN(Y,L^\delta)\longrightarrow
       \begin{cases}
           0 & \delta\le\delta_c(t),\\
           +\infty & \delta>\delta_c(t).
       \end{cases}
\]
The assertion also holds if the two sequences must be the same
and take values in $\{-1,1\}$.
\end{thm}

For example, $\delta_c(0)$ is between $0.1952668647$ and
$0.1952668648$, and $\delta_c(1/100)$ is between $0.19859$ and
$0.19860$. Both the range of $u$ in \eqref{eq:threshold} and the
small difference between the maximum and the value at $u=2$
will matter. Define
\begin{equation}\label{eq:gamma}
 \begin{split}
 g_t(\delta,u)&=2^{1/u-1}-1-t(1-1/u)+\delta(2^u-1)/u,\\
 \gamma_t(\delta)&=\min_{1\le u\le2}g_t(\delta,u),\qquad
 \delta_2(t)=\frac{t+r/\sqrt 2}{8r-3}.
 \end{split}
\end{equation}

For $0\le t\le1$, $0<\delta\le1$ let $u=u_t(\delta)$ denote
the unique minimizer in \eqref{eq:gamma}. It is $2$ up to and
including $\delta_2(t)$, and otherwise is determined in $(1,2)$ by
\begin{equation}\label{eq:saddle}
    \delta I_0(2^u)=t+r 2^{1/u-1},\qquad I_0(z)=z\log z-z+1 .
\end{equation}
For $B>1$ with $0<\delta=(\log B)/\ell\le1$, put
\begin{equation}\label{eq:scale}
      K_u=1+(2-u)\sqrt{\log B},\qquad
      A_t(B)=L^{\gamma_t(\delta)} K_u^{-1/u}.
\end{equation}
In particular the power of $L$ in this expression uses the
actual value of $\log B/\ell$, which may vary with $X$.

\begin{thm}\label{th:window}
Uniformly for $0\le t\le7/500$ and $\ell\le B\le L^{1/5}$,
\begin{equation}\label{eq:asymp}
                   \cN(XL^{-t},B)\asymp_F A_t(B).
\end{equation}
The same two-sided estimate holds with identical sequences of signs.
\end{thm}

For $B=L^\delta$ the first change in this estimate occurs at
$\delta_2(t)$, which is strictly below $\delta_c(t)$ for
$0\le t\le7/500$. For example at $t=0$ it is $0.19257167\ldots$.
Up to that point the order is $L^{1/\sqrt 2-1-t/2}B^{3/2}$.
The factor $K_u^{-1/u}$ describes the transition as the
minimizer leaves $2$.

For fixed $0\le t\le 7/500$, $\delta_2(t)<\delta_0\le1/5$
and $\lambda\in\R$ the proof gives, at
$B=L^{\delta_0}\ell^\lambda$ and $u_*=u_t(\delta_0)$,
\begin{equation}\label{eq:fixed}
   \cN(XL^{-t},B)\asymp_{F,t,\delta_0,\lambda}
              L^{\gamma_t(\delta_0)}
              \ell^{(\lambda(2^{u_*}-1)-1/2)/u_*}.
\end{equation}
In particular the order at $\delta_0=\delta_c(t)$, $\lambda=0$
is $\ell^{-1/(2u_*)}$. At the same $\delta_0$ and
$\lambda=1/(2(2^{u_*}-1))$ the norm stays between two positive
constants. We do not determine a limiting constant.

\begin{figure}[ht]
\centering
\begingroup\small\setlength{\unitlength}{1pt}
\begin{picture}(420,150)(-35,-21)
  \color{ink!7}\polygon*(0,0)(55.008,0)(247.529,112)(0,112)
  \color{ink!18}\polygon*(55.008,0)(247.529,112)(312.585,112)(300.924,104)(289.262,96)(277.601,88)(265.940,80)(254.279,72)(242.619,64)(230.958,56)(219.298,48)(207.638,40)(195.978,32)(184.318,24)(172.659,16)(160.999,8)(149.340,0)
  \color{ink!35}\polygon*(350,0)(149.340,0)(160.999,8)(172.659,16)(184.318,24)(195.978,32)(207.638,40)(219.298,48)(230.958,56)(242.619,64)(254.279,72)(265.940,80)(277.601,88)(289.262,96)(300.924,104)(312.585,112)(350,112)
  \color{ink}\linethickness{0.95pt}
  \polyline(55.008,0)(247.529,112)
  \polyline(149.340,0)(160.999,8)(172.659,16)(184.318,24)(195.978,32)(207.638,40)(219.298,48)(230.958,56)(242.619,64)(254.279,72)(265.940,80)(277.601,88)(289.262,96)(300.924,104)(312.585,112)
  \color{black}\linethickness{0.4pt}
  \put(0,0){\vector(1,0){365}}\put(0,0){\vector(0,1){123}}
  \put(370,-2){$\delta$}\put(-11,120){$t$}
  \put(50,65){\makebox(0,0){I}}\put(175,50){\makebox(0,0){II}}
  \put(298,33){\makebox(0,0){III}}
  \put(108,40){\makebox(0,0)[r]{$\delta_2(t)$}}
  \put(243,56){\makebox(0,0)[l]{$\delta_c(t)$}}
  \put(35,0){\line(0,-1){3}}\put(35,-7){\makebox(0,0)[t]{$0.192$}}
  \put(105,0){\line(0,-1){3}}\put(105,-7){\makebox(0,0)[t]{$0.194$}}
  \put(175,0){\line(0,-1){3}}\put(175,-7){\makebox(0,0)[t]{$0.196$}}
  \put(245,0){\line(0,-1){3}}\put(245,-7){\makebox(0,0)[t]{$0.198$}}
  \put(315,0){\line(0,-1){3}}\put(315,-7){\makebox(0,0)[t]{$0.200$}}
  \put(0,0){\line(-1,0){3}}\put(-6,0){\makebox(0,0)[r]{0}}
  \put(0,40){\line(-1,0){3}}\put(-6,40){\makebox(0,0)[r]{0.005}}
  \put(0,80){\line(-1,0){3}}\put(-6,80){\makebox(0,0)[r]{0.010}}
  \put(0,112){\line(-1,0){3}}\put(-6,112){\makebox(0,0)[r]{0.014}}
\end{picture}
\endgroup
\caption{Two changes for $B=L^\delta$. In I the second
moment gives the order of the norm. In II the minimizer is
below two and the norm still tends to zero. In III it tends
to infinity. The norm tends to zero on both separating curves.
The statements concern fixed points. Beyond this range
Theorem~\ref{th:row} gives bounds with an additional term
in the upper estimate.}
\label{fig:phase}
\end{figure}

\subsect{Where a large sum can occur}
For $z\bmod k$ put
\[
 E_{I'}(k,z)=\#\{n\in I'\cap\Z:n\equiv z\bmod k\}
                            -\#(I'\cap\Z)/k .
\]
On shortening both indices sufficiently, the following estimate
allows the weights to distinguish the roots.

\begin{thm}\label{th:inside}
Let $I'\subset[X,2X]$ be any interval, $0\le B=o(L)$,
$T=\ell+B$, $Y_0=XL^{-10}$. For arbitrary coefficients on
the respective roots, each of modulus at most one,
\begin{align}
  &\frac1X\left|
    \sum_{\substack{m,d\le Y_0\\md\le Xe^B}}
    \sum_{\substack{z\bmod md\\ md\mid F(z)}}
       \alpha(m,z\bmod m)\beta(d,z\bmod d)\,E_{I'}(md,z)
                         \right| \notag\\
  &\hspace{35mm}\ll_F (1+B)T^{3/2}/\sqrt L .                         \label{eq:inside}
\end{align}
\end{thm}

Here is the bound for all the other terms. Write
$\cN_{\rm row}(Y,B)$ for \eqref{eq:N} restricted to $m>Y_0$.

\begin{thm}\label{th:row}
Uniformly for $0\le t\le1$, $\ell\le B\le L/\ell^4$ and
$Y=XL^{-t}$ we have
\begin{align}
  \cN_{\rm row}(Y,B)&\asymp_F A_t(B),\notag\\
  A_t(B)&\ll_F \cN(Y,B)\ll_F A_t(B)+B^{5/2}/\sqrt L .\label{eq:double}
\end{align}
For the lower bound it suffices to keep the rectangle
$0.56Y<m\le0.61Y$, $d\le L^t e^B$. Both lower bounds
hold also with identical sequences of signs.
\end{thm}

Thus for $B=o(L^{1/5})$ the part with $m,d\le Y_0$ is $o(1)$.
At the other extreme, if $Y=X$ and one may choose the first
coefficient separately on each root, the column $d=1$ alone
gives a positive lower bound even for $B=0$. Indeed,
take $3X/4<m\le 4X/5$, so that $X_I/m$ stays a fixed distance
from all integers. Use the sign of each discrepancy, and sum
$\rho(m)$ over these $m$ by Lemma~\ref{lem:weights} below.
In \eqref{eq:N} we must combine the roots of $m$ before making
this choice.

\subsect{A connection with parity}
A sufficient hypothesis in \cite[(1.2) and (1.3)]{Rigidity}
uses a sum of the form \eqref{eq:N} for a general sequence and
allows the product up to $X^2\exp(-W)$ with $W=o(L)$.
For the values of $F$, changing the normalization of the reference
term from $X_I$ to $X$ costs $O_F(L^2/X)$ in \eqref{eq:N}
for $Y\le X$. For $B=L^\delta$ with $0<\delta\le\delta_c(t)$ and
$0\le t\le7/500$, the terms up to $Xe^B$
can therefore be removed from that test with error $o(1)$.
In the divergent range of Theorem~\ref{th:threshold} our proof
uses only a rectangle contained in the support. The same lower
bound persists if the product limit is increased. This last fact
needs the support of the construction, since the norm in
\eqref{eq:N} need not increase under an arbitrary enlargement.

The parity criterion permits stricter individual limits.
The lower bound here leaves this possibility open.
Theorem~\ref{th:inside} still falls short of a product of size
$X^{4/3}$, such as a pair of factors of size $X^{2/3}$ in
the three-factor problem of \cite{Bands}. We obtain no
cancellation of the mean Liouville sign of $F(n)$ from these
theorems alone.
\subsect{Earlier estimates}
A classical question about $\rho$ concerns all roots $z/k$
taken together as $k$ varies. Hooley \cite{Hoo64} proved their
equidistribution. See Duke, Friedlander and Iwaniec \cite{DFI}
for prime moduli and negative discriminant, and T\'oth
\cite{Toth} for positive discriminant. For linear Weyl sums
on multiples in the latter case see Ngo \cite{Ngo}.
See Marklof and Welsh
\cite{MW} and Krishnan \cite{Kri} for statistics on shorter
scales for real quadratic discriminants. We will need information
on two roots \emph{of the same modulus}, together with a test
on the remaining factor $F(n)/m$ at the two arguments.

The Type II estimate of Grimmelt and Merikoski
\cite[Theorem~1.5]{GQ} treats $a n^2+h$ with $h>0$ squarefree,
$(a,h)=1$, a smooth test on $n$, bounded coefficients and
squarefree support on the shorter variable. They allow $h$
to vary. For a fixed $F$ the estimate in \cite[Theorem~2.1]{Sectors}
permits separate weights on roots and gives, in the notation
of Theorem~\ref{th:inside}, a bound before division by $X$ of
\[
 L^{O(1)}\left(\sqrt{MX}+X(MD^4/X^2)^{1/8}\right)
\]
on $M<m\le 2M$, $D<d\le 2D$ with $MD\ge X$ and $MD^4\le X^2$.
For $M\asymp D\asymp\sqrt X$ the latter condition fails.
For $M$ near $X$, even a small loss in the first term would
affect the threshold.

A related use of signs occurs in \cite[p.~6]{Rough}. In a
comparison of the full values $n^2+1$ with a dense sequence,
the author takes products $md=n^2+1$ with both
indices of size $X$, assigns independent signs to the columns
and chooses the signs of the resulting row sums.
In \eqref{eq:N} we ask for $md\mid F(n)$. Our lower bound
uses $m\asymp XL^{-t}$ and $d\le X^{o(1)}$. Assigning
one sign to all columns with the same distinguished prime
lets the contributions of many divisors of $F(n)/m$ add
before taking the second moment in the signs.

\subsect{Two sources of cancellation}
The proof of Theorem~\ref{th:inside} occupies
Sections~\ref{sec:tools}--\ref{sec:ends}. When one variable has
a divisor of suitable size, we work directly with the Fourier
coefficients of the roots. We use Xiyu Hu's exchange of a prime
for a difference \cite[Sections~5--7]{Hu}, here with a general
divisor. Hu uses several primes to study the greatest prime
factor in degree at least three. In degree two a single
reciprocal can retain the entire modulus after the exchange.
We estimate a high moment in the spirit of Bourgain and Garaev
\cite{BGP,BGR}. The remaining products require another
argument. When each variable has a substantial part composed
of small primes, we translate the second column of a matrix
of determinant one. In a fourth moment this kills every rectangle whose two
row indices and two column indices are both distinct. A sieve on the
product handles the cases left over.

Sections~\ref{sec:division}--\ref{sec:signs} treat
$Y_0<m\le Y$ and the transposed sum. For $m$ of size $X/H$
we observe about $H$ integers on each root. Suppose that a
part of $m$ with small prime factors has $R$ roots. A single
observation can supply many columns, as in the opening example.
The $RH$ observations come from a single progression before
the $R$ roots are imposed. We bound the variance of a sum
of functions of their prime divisors. We first average over
differences of the $R$ positions, then use an orthogonal
projection in each prime coordinate. This allows us to
truncate highly uneven contributions to the row.

For a suitable divisor count, the moment of order $u$ costs
$O(B^{2^u-1})$. When $u<2$ is fixed, only a part of relative
size $O(1/\sqrt{\log B})$ is needed close to the truncation.
At $u=2$ we need the whole moment. Our upper bound and the
construction of signs both give the scale
$(RH B^{2^u-1}/K_u)^{1/u}$ on the rows that contribute
most to the sum. In the lower bound a single success can
suffice for fixed $u<2$. When $u$ reaches $2$ we allow
many successes, giving one sign to each group of columns
that share a distinguished prime.

\section{Root counts and a sieve on short lists of primes}\label{sec:tools}

We use $m\sim M$ for $M<m\le 2M$, $e(t)=\exp(2\pi i t)$
and $e_q(t)=e(t/q)$. Inside $e_q$ a fraction with denominator
prime to $q$ stands for modular division, unless indicated
otherwise. The functions $\omega,\Omega$ count prime factors
without and with multiplicity, and $\tau$ counts divisors.
Constants may depend on $F$ and on fixed exponents or fixed
parameters in a statement. We take $X$ sufficiently large.

Remove a fixed finite set $\cB$ of primes including those
dividing $2a\Delta$. We enlarge it by a fixed amount in
Section~\ref{sec:roots}. All other primes are called good.
A good prime is split if $\Delta$ is a square modulo it, inert
otherwise. Write $\cP(y)$ for the good split primes up to $y$.
The prime number theorem in fixed progressions and partial
summation give
\begin{equation}\label{eq:mert}
  \sum_{p\in\cP(y)}\frac1p=\tfrac12\log\log y+O_F(1),
       \qquad \sum_{p\le y}\frac{\log p}p\ll \log y
                  \qquad (y\ge3).
\end{equation}

\begin{lem}\label{lem:weights}
There is a multiplicative function $w$ with $w(1)=1$,
$w(p^\nu)=2$ at good split primes, $0$ at inert primes and
a sufficiently large fixed constant at primes of $\cB$
for all $\nu\ge1$. We have
\[
  \rho(j)\le w(j)\ll_F\tau(j),\qquad w(jk)\le w(j)w(k),
       \qquad \sum_{j\le Z}\rho(j)\sim C_F Z\quad(C_F>0).
\]
Also, for $Z\ge3$ and $A\ge0$,
\begin{equation}\label{eq:moments}
 \sum_{j\le Z}w(j)\ll_F Z,\qquad
 \sum_{j\le Z}\frac{w(j)}j\ll_F \log Z,\qquad
 \sum_{j\le Z}\tau(j)^A(3/2)^{\Omega(j)}
              \ll_A Z(\log Z)^{O_A(1)}.
\end{equation}
\end{lem}

\begin{proof}
The identity $(2az+b)^2=4aF(z)+\Delta$ gives boundedly
many roots at a power of any fixed prime, uniformly in the
exponent. Indeed the number of square roots of $\Delta$
modulo $p^\nu$ is bounded in terms of $p$ and its valuation
in $\Delta$, and the linear map has fibres of size at most
$p^{\operatorname{ord}_p(2a)}$. At a good prime each root lifts
uniquely. This proves the local assertions.

For the means let $\chi$ be the primitive quadratic character
of $\Q(\sqrt\Delta)$. Away from $\cB$ both Dirichlet series
have Euler factors of $\zeta(s)L(s,\chi)/\zeta(2s)$.
The quotient of each series by $\zeta(s)L(s,\chi)$ has
absolutely convergent Dirichlet series for $\Re s>1/2$ and
positive value at $1$. By the hyperbola method and boundedness
of the partial sums of $\chi$,
$\sum_{j\le Z}(1*\chi)(j)=ZL(1,\chi)+O_F(\sqrt Z)$.
Convolution gives both means, with positive constants by
Dirichlet's nonvanishing theorem. The harmonic bound follows.
For the last bound insert $Z/j$ and use the Euler product up
to $Z$. Its local factors are $1+O_A(1/p)$, including a finite
factor at $2$.
\end{proof}

\subsect{Sieve weights}
Here and later a density for a collection of local events
means their probability with independent uniform choices
at different primes. The following elementary construction
will apply with $g(p)=2/(p+1)$.

\begin{lem}\label{lem:sieve}
Fix $\eta>0$. There is $v_0=v_0(\eta,F)$ such that for any
$y\le X^{1/v_0}$ and any subset $\cP'$ of $\cP(y)$ one has
\[
  U^-(q)\ \le\ \ind_{p\nmid q\ (p\in\cP')}\ \le\ U^+(q),
  \qquad
  U^\pm(q)=\sum_{d\mid q}\lambda^\pm(d).
\]
The coefficients vanish outside squarefree products of
primes of $\cP'$ of size at most $X^\eta$ and satisfy
$|\lambda^\pm|\ll 1+\ell$. With
$g(d)=\prod_{p\mid d}2/(p+1)$ on these products,
\[
 \tfrac12 \prod_{p\in\cP'}(1-g(p))
 \le \sum_d\lambda^\pm(d)g(d)
 \le 2\prod_{p\in\cP'}(1-g(p)).
\]
\end{lem}

\begin{proof}
Omit empty bands and in
$(y^{2^{-i-1}},y^{2^{-i}}]$, $i\ge0$, let $U_i,L_i$
be the even and odd Bonferroni sums through orders
$k_i=2(K_0+i)$ and $k_i-1$ for avoidance. Thus
$U_i\ge\ind_{\rm avoid}\ge L_i$. Use
\[
       U^+=\prod_i U_i,\qquad
       U^-=\prod_i U_i-\sum_i(U_i-L_i)\prod_{s\ne i}U_s .
\]
Telescoping proves the pointwise lower bound since $U_i\ge0$.
Under independent divisibilities of probabilities $g(p)$
the avoidance probability in each band is bounded below by
a constant, by \eqref{eq:mert}. The expected difference
$U_i-L_i$ is at most $C^{k_i}/k_i!$. Thus the sum of the
relative errors can be made smaller than $1/10$ with $K_0$
fixed. Independence gives the two mean bounds. Each monomial
has index at most $y^{\sum_i k_i2^{-i}}\le X^\eta$ by choice
of $v_0$. The bands are disjoint and there are $O(1+\ell)$
of them.
\end{proof}

\section{Quadratic forms and matrices in boxes}\label{sec:roots}

We give the counting results we need, including the dependence
on auxiliary congruences. The box estimate is the determinant-one
case of \cite[Lemma~2.1]{Quad}.

\subsect{Representatives}
For $Q=[A,B_0,C_0]$ write $Q(t,u)=At^2+B_0tu+C_0u^2$ and
$\br vz=Q(v+z)-Q(v)-Q(z)$. There is a fixed finite list
of integral forms $Q$ of discriminant $\Delta$, containing
$[1,b,ac]$, with the following property. For any $q\mid F(n)$
with $q>0$ we can choose $Q$ and integral columns
$\gamma=(v,z)$ of determinant one with
\begin{equation}\label{eq:rep}
  Q(v)=q,\qquad \br vz=2an+b,\qquad Q(z)=aF(n)/q,\qquad
  |v|\asymp\sqrt q,\qquad |z|\ll (1+|n|)/\sqrt q .
\end{equation}
Either prescribed coordinate of $v$ can be taken positive and
of size $\asymp\sqrt q$. Indeed use $[1,b,ac]$ on the lattice
of basis $(\sqrt q,0)$, $(an/\sqrt q,1/\sqrt q)$.
Its coefficients on this basis are exactly the first three
quantities of \eqref{eq:rep}. The form cannot vanish on a
nonzero lattice vector since its discriminant is nonsquare.
By integrality the shortest vector is bounded away from zero,
and by Minkowski's theorem its length is bounded above.
Complete it to an oriented basis, reducing the parallel
component of the second vector modulo the first. Its orthogonal
component has length the reciprocal of the first length.
The basis and its inverse are bounded. The coordinates $v,z$
of the initial basis and the new coefficients now work. Include
rotations through multiples of $\pi/2$ in the choice of bases.

For fixed $Q$ the matrix recovers $q,n$ exactly. Two completions
of $v$ differ by an integral multiple of $v$, so there are at
most $a$ possible $n$ in $[0,q)$ for fixed $Q,v$, since
$q\mid a(n_1-n_2)$. Having chosen \eqref{eq:rep} for $n=n_0$,
we can use $z+ajv$ at $n=n_0+qj$, with
\begin{equation}\label{eq:translate}
            Q(z+ajv)=a F(n_0+qj)/q .
\end{equation}
This algebraic formula for a translated column uses no size
bound on $j$.

Conversely, for any of the forms and any matrix of determinant
one put
\[
             q_\gamma=Q(v),\qquad
             n_\gamma=(\br vz-b)/(2a).
\]
The identity $\br vz^2-4Q(v)Q(z)=\Delta$ shows that
$q_\gamma\mid F(n_\gamma)$ if $n_\gamma\in\Z$ and $a\mid Q(z)$.
These conditions are invariant under the translation above,
which sends $n_\gamma$ to $n_\gamma+jq_\gamma$.

\subsect{Local probabilities}
Enlarge $\cB$ to include the prime divisors of every $A$
in the list. These coefficients and the $C_0$ are all nonzero.
Let $\gamma$ be uniform in $\SL_2(\Z/d\Z)$. Its first column
is uniform among primitive vectors, meaning vectors whose
entries have no common prime factor with $d$. For a given
first column there are $d$ completions. In particular
\begin{equation}\label{eq:J}
                J(d)=\#\SL_2(\Z/d\Z)
                     =d^3\prod_{p\mid d}(1-p^{-2}).
\end{equation}
Put $g(d)=\Prob(d\mid Q(v))$, with the form understood.
It is multiplicative by the Chinese remainder theorem. At a
good prime,
\begin{equation}\label{eq:g}
       g(p^\nu)=\frac{w(p^\nu)}{p^{\nu-1}(p+1)}
                    \qquad(\nu\ge1).
\end{equation}
Indeed, among the $p^{\nu-1}(p+1)$ primitive directions
modulo $p^\nu$ there are exactly two isotropic ones in the
split case and none in the inert case. A direction is a vector
up to a unit scalar, and isotropy means that $Q$ vanishes.
In the split case the two directions modulo $p$ lift uniquely
by simplicity. At a bad prime the number of such directions
is bounded uniformly in $\nu$, by working in the two charts
$Q(1,u), Q(t,1)$ and applying the square-root argument of
Lemma~\ref{lem:weights}. Thus $g(d)\le w(d)/d$ on increasing
the fixed constant in $w$.

For a matrix of determinant one write
\begin{equation}\label{eq:Bj}
      B_d(\gamma,j)=\ind_{ad\mid Q(z+ajv)},\qquad
      c_d(\gamma)=d^{-1}\sum_{j\bmod d}B_d(\gamma,j).
\end{equation}
The test is periodic modulo $d$ in $j$, depends only on
$\gamma\bmod ad$, and $c_d(\gamma)\le w(d)/d$. In fact, for
$p^\nu\parallel d$, the map from $j\bmod p^\nu$ to the direction
of $z+ajv$ modulo $p^{\nu+\operatorname{ord}_p(a)}$ is injective.
In the basis $(v,z)$ the second coordinate is one. Count isotropic
directions there and multiply the bounds. This argument also
applies to matrices defined just modulo $ad$.

\begin{lem}[Matrices in a box]\label{lem:box}
Write $v=(t,u)$ and $z=(h,k)$. Let $t,u,h$ range over real
intervals $I_t,I_u,I_h$ with $t\asymp\sqrt R$ positive,
$|u|\ll\sqrt R$, $|h|\ll Z/\sqrt R$, $1\le R\le Z$.
Prescribe a class modulo $d$, $1\le d\le Z$, of determinant
one. The number of integral matrices of determinant one
in this box and class is
\begin{equation}\label{eq:box}
      \frac{\cV}{J(d)}+O_\xi(Z^{1+\xi}R^{-1/4}),
       \qquad
      \cV=\frac{|I_u||I_h|}{\zeta(2)}\int_{I_t}\frac{\dd t}{t},
\end{equation}
for any $\xi>0$. Lengths in $\cV$ are real lengths.
\end{lem}

\begin{proof}
Use stars for representatives of the prescribed entries.
Fix $t\equiv t_*\bmod d$. With $h=h_*+di$, $u=u_*+dj$
the condition $k=(1+hu)/t\equiv k_*\bmod d$ is
\[
   dij+u_*i+h_*j+(1+h_*u_*-tk_*)/d\equiv 0\bmod t.
\]
Write $t=t_0t_1$ with $(t_0,d)=1$ and all prime factors
of $t_1$ dividing $d$. Modulo $t_1$, $u$ is a unit and
there is one $i$ for each $j$. Modulo $t_0$ the pairs are
given by $u$ a unit and $h=-1/u$. There are $t_1\varphi(t_0)$
pairs in a full period. At additive frequencies $(s,l)$
modulo $t$, the complete sum has modulus at most
\[
                 t_1\tau(t_0)\sqrt{t_0(s,l,t_0)}
\]
by the Weil bound for Kloosterman sums, for instance
\cite[Lemma~10.4]{Maynard}.

On completing both intervals the normalized coefficients
at nonzero centred frequencies $s$ are $O(1/|s|)$.
At zero they are $O(Z/R)$ for $i$ and $O(1)$ for $j$.
For $(s,l)\ne(0,0)$ bound $\sqrt{(s,l,t_0)}$ by
$\sum_{b'\mid(s,l,t_0)}\sqrt {b'}$. At least one harmonic
sum is $O(\log(2Z)/b')$. This gives
$\ll_\xi(Z/R)\sqrt{tt_1}Z^\xi$ for the error at fixed $t$.
Use
\[
  \sum_{t\ll\sqrt R}\sqrt {t_1}\ll\sqrt R
        \prod_{p\mid d}(1-p^{-1/2})^{-1}\ll_\xi\sqrt R\,Z^\xi
\]
and start with a smaller $\xi$.

The zero term, up to $O(Z/R)$ from rounding, is
\[
        \frac{|I_h||I_u|}{d^2 t}
              \sum_{\substack{b'\mid t\\(b',d)=1}}\frac{\mu(b')}{b'}.
\]
For $(b',d)=1$ the sum of $1/t$ over $I_t$ with
$b'\mid t$ and $t\equiv t_*\bmod d$ is
$(db')^{-1}\int_{I_t}\dd s/s+O(R^{-1/2})$.
Sum up to $b'\ll\sqrt R$, then extend the absolutely
convergent main series. The error is
$O(ZR^{-1/2}\log(2Z))$ and the series gives \eqref{eq:box}.
\end{proof}

\subsect{Two uses of the volume}
For $q\asymp R$ and $0\le n_0<q$ the chosen matrices
in \eqref{eq:rep} lie in boxes with $Z\asymp R$ and total
volume $O_F(R)$. When $n\in I$ and $q\asymp R=X^{1+o(1)}$,
use $Z=\max(X,R)$ and $|h|\ll X/\sqrt R$. Then the volume
is $O_F(X)$ even if $R>X$. In both settings with $R=X^{1+o(1)}$
the error per class is $O_F(X^{0.8})$. These uses require only
the injection into a finite union of boxes. We may enlarge
a sum to those boxes once its summands are nonnegative.

\section{Exchanging a divisor for a difference}\label{sec:exchange}

The next estimate supplies cancellation for all balanced
pairs except those with a restricted factorization. It is
useful to state it also for divisor-bounded coefficients.

\begin{thm}\label{th:ex}
Fix $0<\kappa<1/10$ and $A_0\ge0$. There are constants
$C,c_1>0$ depending only on these parameters and $F$ with
the following property. Let
\[
 X^\kappa\le M,D\le X^2,\quad C\sqrt{L\ell}\le V\le\kappa L/16,
                  \qquad 1\le |h|\le MD,\quad h\in\Z .
\]
Let $|\alpha(m,z)|\le\tau(m)^{A_0}$ and
$|\beta(d,z)|\le\tau(d)^{A_0}$, with $\beta$ supported on
$d$ having a divisor in $[e^V,X^{\kappa/4}]$. Then
\begin{equation}\label{eq:ex}
 \left|\sum_{m\sim M,\,d\sim D}
 \sum_{\substack{n\bmod md\\md\mid F(n)}}
      \alpha(m,n\bmod m)\beta(d,n\bmod d)e_{md}(hn)\right|
           \ll MD\exp(-c_1 V^2/L).
\end{equation}
\end{thm}

For fixed power ranges of the specified divisor this is a
power saving, including at $M=D$. There is no prescribed
factorization of its coefficient $\beta$. The proof continues
through Section~\ref{sec:energies}.

\subsect{Keeping an inverse modulo the product}
First take $d$ prime to $\cB$. For $0\le n_0<m$ a root
modulo $m$ choose \eqref{eq:rep} with $q=m$, $v=(t,u)$,
$u\asymp H=\sqrt M$ positive. Use $z=(z_1,z_2)$ for the
completion after translating to $n=n_0+mj$. Put
\[
  L_v=At+\frac{B_0+b}{2}u,\qquad
  T_\theta(t)=At+\left(\frac{B_0-b}{2}-a\theta\right)u .
\]
These are integers because $B_0^2\equiv b^2\bmod 4$.
Using the determinant in the cross term and then the
discriminant gives
\[
       m z_2=L_v+anu,\qquad
       (L_v+anu)T_n(t)=Am-a u^2 F(n).
\]
Thus if $md\mid F(n)$ and $\theta_d\equiv n\bmod d$,
\begin{equation}\label{eq:oneinv}
      \frac n{md}=\frac{z_2}{aud}-\frac{L_v}{aumd},
             \qquad z_2 T_{\theta_d}(t)\equiv A\bmod aud.
\end{equation}
The fractions in the equality are real.

For each root $\theta_d$ modulo $d$ there is exactly one lift
modulo $md$ with the given reductions if $(T_{\theta_d}(t),d)=1$
and none otherwise. Indeed invertibility is necessary by
\eqref{eq:oneinv}. At a prime $\pi\mid d$, $\pi\nmid m$,
there is no further restriction. If $\pi\mid(m,d)$ then
$\pi\nmid u$ by primitivity and $\pi\nmid A$. We have
\[
     T_{\theta_d}(t)\equiv-(b+a(n_0+\theta_d))u\bmod\pi .
\]
The two roots modulo $\pi$ are simple. Invertibility holds
exactly for the matching root, which lifts uniquely to the
full power in $md$. For instance for $F(n)=n^2+1$ and
$m=d=5$, $n_0=2$, only $\theta_d=2$ works and the lift is
$7\bmod25$.

\subsect{Discarding integers with many prime factors}
Choose a small fixed $\epsilon_0>0$, then take $C$ large.
Write
\begin{equation}\label{eq:kR}
          k=\lceil 16L/V\rceil,\qquad
          R=\lfloor\epsilon_0 L/k^2\rfloor .
\end{equation}
We may suppose $R/\ell$ exceeds any required constant.
Initially remove $m,d$ with $\Omega(m)>R$ or $\Omega(d)>R$.
By Lemma~\ref{lem:weights} this costs $\ll MD e^{-c_2R}$
for some $c_2>0$. Next fix $d_0$, the part of $d$ supported
on $\cB$, and a root modulo $d_0$. Move $d_0$ to $m$.
A root on $md_0$ supplies the old root on $m$ and the
restriction to the chosen root on $d_0$. The old $\beta$
is read by the Chinese remainder theorem from that fixed root
and the root on $d/d_0$. This reindexing retains all
multiplicities at common primes. There are $L^{O_F(1)}$
choices of $d_0$ and its root since $\Omega(d_0)\le R$.

Rename the new variables and lengths as $m,d,M,D$.
Now $(d,\prod_{\pi\in\cB}\pi)=1$, $\Omega(d)\le R$,
$\Omega(m)\le 2R$, $H=\sqrt M\ge X^{\kappa/2}$ and
$H\le X^{1+O_F(\epsilon_0)}$, with $MD$ unchanged.
For each original $d$ in the support select a divisor as in
the theorem, remove its part on $\cB$ and denote what remains
by $p$. Split into dyadic intervals
\begin{equation}\label{eq:pC}
       p\sim P,\quad d=pc',\quad c'\asymp C_1=D/P,\quad
       P\ge e^{V/2},\qquad P/H\ll X^{-\kappa/4}.
\end{equation}
Indeed $d_0\le\exp(O_F(R))$ and $R\ll\epsilon_0 V$.
We stress that $p$ need not be prime.

Choose the representatives above, separating at most $a$
choices so that for a given $Q,v$ there is at most one
$n_0$. We can also omit vectors with $\Omega(|t|)>R$
or $\Omega(u)>R$. The case $t=0$ is impossible for large
$H$. The number of discarded vectors is
$\ll H^2 L^{O(1)} e^{-c_3 R}$ by \eqref{eq:moments}.
In paying for the weights we may use Cauchy--Schwarz on the
chosen vectors, since
\[
    \sum_v\tau(Q(v))^{2A_0}
       \le \sum_{m\sim M}\rho(m)\tau(m)^{2A_0}
       \ll M L^{O(1)} .
\]
A root of $m$ has at most $O_F(w(d))$ lifts to roots of
$md$ by the local description above. The original divisor
weights are bounded by the new ones times a power of
$\tau(d_0)\ll L^{O_F(1)}$. Thus this second removal still
costs $\ll MD e^{-c_4R}$ after all choices. On the remaining
variables the weights are $\le e^{O(R)}$.

\subsect{The exchange}
Factor $au=u_0 w_1$, with $u_0$ supported on $\cB$ and
$w_1$ prime to $\cB$. Fix $Q$, the choice among representatives,
$u,c'$, a root $\theta\bmod c'$, and a class for $p\bmod u_0$.
Put
\[
                          q=w_1c',\qquad f_t=T_\theta(t).
\]
The factor $e(-hL_v/(aumd))$ in \eqref{eq:oneinv} separates
into a sum of products of functions of $t$ and of $d$, of
bounded total cost. To see this, expand in a Fourier series
in $d/D$, with a smooth cutoff supported in $(1/2,3)$ and
equal to one on $[1,2]$. Two bounded derivatives suffice,
since $|h|\le MD$ and $|L_v|\ll u$. In the splitting of
$e_{aud}(hz_2)$, the part $e_{u_0}(hz_2/(w_1d))$ is known
from $t$ and the fixed data. Indeed $z_2$ is unchanged
modulo $au$ under the translation, and $d\bmod u_0$ is fixed.
For every $\theta_d$ over $\theta$ we have
$T_{\theta_d}(t)\equiv f_t\bmod q$, since $w_1\mid u$.
The condition $(f_t,q)=1$ can be put on $t$, and invertibility
modulo $p$ can be read on $r'=t\bmod p$.

After extracting factors $e^{O(R)}$ and the summable Fourier
weights, the remaining sum has the form
\begin{equation}\label{eq:S}
    S=\sum_{p,\theta_d,r'} b_{p,\theta_d,r'}
       \sum_{\substack{t\in\cT\\t\equiv r'\bmod p}}
       a_t\,e_{pq}\left(\frac{h A}{u_0 T_{\theta_d}(t)}\right),
                  \qquad |a_t|,|b_{p,\theta_d,r'}|\le1 .
\end{equation}
Here $\cT$ and $a_t$ are common to all triples. In particular
the choice of divisor, the support of the second coefficient
and its whole dependence on $p$ are on the outside.

Cauchy--Schwarz on the triples costs $\ll P^2 e^{O(R)}$ in
$|S|^2$. In each square put $x-y=pj$. The phase after
subtraction is
\begin{equation}\label{eq:exphase}
                     e_q\left(\frac{-hA^2j}{u_0 f_x f_y}\right).
\end{equation}
First subtract fractions modulo $pq$, using
$T_{\theta_d}(x)-T_{\theta_d}(y)=Apj$. Then the factor $p$
in the numerator reduces the modulus to $q$. No inverse of
$p$ modulo $q$ is involved.

The square is independent of the lift $\theta_d$, of which
there are at most $e^{O(R)}$ choices. We can sum over
\emph{all} integers $p\sim P$ and classes $r'\bmod p$,
keeping the original $a_t$ fixed. Here positivity needs
justification even on an added class with no available lift.
On that class put
\[
  J_p(x,y)=\frac{(x-y)/p}{f_x f_y}\pmod q .
\]
For any three elements we have
$J_p(x,z)-J_p(y,z)=J_p(x,y)$ by affinity of $f$. Anchor at
one $z$ if the class is nonempty. This expresses the sum
of $a_x\ov{a_y}$ times \eqref{eq:exphase} over the class as
an absolute square. The empty class costs zero.

The diagonal in all squares is $O(PH)$. For $j\ne0$ the
pair $x,y$ determines $p=(x-y)/j$. Group by a common class
$r'\bmod |j|$ and separate $(x-y)/j\in(P,2P]$ by discrete
Fourier inversion on a cycle of length $\asymp H$ large
enough to avoid wraparound. The sum of the absolute normalized
Fourier coefficients is $O(L)$ by the geometric series.
Write $\cT_{j,r'}=\cT\cap(r'+|j|\Z)$, and let $\cD_{j,r'}$
be the supremum of
\[
  \left|\sum_{x,y\in\cT_{j,r'}} a'_x b'_y
                e_q\left(\frac{-hA^2 j}{u_0 f_x f_y}\right)\right|
\]
over two systems of coefficients of modulus at most one.
We have proved
\begin{equation}\label{eq:DS}
       \frac{|S|^2}{(PH)^2}\ll e^{O(R)}
           \left(\frac PH+\frac L{H^2}
                   \sum_{0<|j|\ll H/P}\sum_{r'\bmod |j|}\cD_{j,r'}\right).
\end{equation}
We may enlarge $\cT_{j,r'}$ to all $0<|t|\ll H$ in the class
with $\Omega(|t|)\le R$, $Q(t,u)\asymp H^2$,
$\Omega(Q(t,u))\le2R$, $(f_t,q)=1$. This removes any
dependence on the fixed class of $p$. A suitable fixed
$C_2$ gives the bounds
\begin{equation}\label{eq:Njs}
   |\cT_{j,r'}|\le N_j=\lceil C_2 H/|j|\rceil,\qquad
     N_j\ge P,\qquad \sum_{0<|j|\ll H/P}|j|N_j^2\ll H^2 L .
\end{equation}

\section{A moment over the modulus and the translation}\label{sec:energies}

Fix $j,r'$ in \eqref{eq:DS} and write $N=N_j$.
For each choice of $u,c',\theta$ in the preceding section
let $E_k$ count tuples $t_1,\ldots,t_{2k}\in\cT_{j,r'}$
with
\begin{equation}\label{eq:Ek}
 hj\sum_{i=1}^{2k}\frac{\sigma_i}{f_{t_i}}\equiv0\bmod q,
 \qquad
 \sigma_i=\begin{cases}1&i\le k,\\-1&i>k.\end{cases}
\end{equation}
Set $q'=q/(hj,q)$. Then
\begin{equation}\label{eq:bil}
         \left(\frac{\cD_{j,r'}}{N^2}\right)^{2k^2}
                      \le q'\left(\frac{E_k}{N^{2k}}\right)^2 .
\end{equation}
Indeed, for the bilinear sum divided by $N^2$, apply the triangle
inequality to the outer $x$ sum and raise the bound to the
$k$-th power by H\"older on that sum, using $|\cT_{j,r'}|\le N$.
Write the modulus of the $k$-th power of the inner sum by
introducing a unit phase in $x$ and expand over $k$ variables
$y$. Remove their weights by the triangle inequality and
apply the same argument to this outer tuple and the inner
$x$ sum. The resulting bound for $(\cD_{j,r'}/N^2)^{k^2}$
is a bilinear Fourier sum on $\Z/q'\Z$. The multiplier is
a unit since $(Au_0,q)=1$ and the common factor of $hj$
has been removed. Each measure at a residue is bounded in
modulus by the multiplicity of that residue as a sum of
$k$ inverses $1/f_t$, divided by $N^k$. Each $\ell^2$ norm
is at most $\sqrt{E_k}/N^k$. The Fourier operator with
unnormalized entries has norm $\sqrt{q'}$, which gives
\eqref{eq:bil}, also for $q'=1$.

\begin{lem}\label{lem:energy}
For any fixed $\eta>0$, if $\epsilon_0$ is sufficiently small
in terms of $\eta,F,\kappa$, then
\begin{equation}\label{eq:En}
        \sum_{u,c',\theta}E_k
           \ll e^{\eta L}\left(H C_1 N^k+N^{2k}\right).
\end{equation}
The size and factor restrictions of
Section~\ref{sec:exchange} remain in force.
\end{lem}

\begin{proof}
Put
\[
  G(Z)=\sum_{i=1}^{2k}\sigma_i\prod_{\nu\ne i}(A t_\nu+Z),
         \qquad \zeta_0=(B_0-\sqrt\Delta)/2 .
\]
The latter is an algebraic integer in $\Q(\sqrt\Delta)$.
Two necessary conditions from \eqref{eq:Ek} are
\begin{equation}\label{eq:twonorms}
        w_1\mid hjG(0),\qquad
        c'\mid hj\,\operatorname{Norm}(G(\zeta_0 u)).
\end{equation}
For the first, $w_1\mid u$. For the second,
$\sqrt\Delta\mapsto 2a\theta+b$ defines evaluation modulo
$c'$ on $\Z[1/2,\sqrt\Delta]$ because $F(\theta)\equiv0\bmod c'$
and $c'$ is odd. The translate in $f_t$ is the image of
$\zeta_0 u$. Multiply by the conjugate to obtain the norm.
This argument permits common factors of $w_1$ and $c'$.

A nonzero integer of size at most $\exp(O_F(kL))$ has at most
\[
       \binom{O_F(kL)+R}{R}
             \le\exp\big(O_F(R\log(2+kL/R))\big)
\]
positive divisors with $\Omega\le R$, by choosing at most
$R$ prime factors. Both integers on the right in
\eqref{eq:twonorms} have this size. When both are nonzero,
choose first the $2k$ integers $t_i$, in at most $N^{2k}$
ways from their common progression and size conditions.
Then choose $w_1$ by the divisor bound. The remaining part
of $u$ has $\ll L^{O_F(1)}$ choices. Now choose $c'$ by the
same bound and $\theta$ in $\le e^{O_F(R)}$ ways. This part
is $\ll N^{2k}e^{\eta L}$ since
\[
         R\log(2+kL/R)\ll
                     \epsilon_0 L(1+|\log\epsilon_0|).
\]

It remains to bound either equality $G(0)=0$ or
$G(\zeta_0 u)=0$ for fixed $u$. In each case we claim
\begin{equation}\label{eq:exact}
               \#\{\text{tuples}\}\le e^{O_F(k^2R)}N^k
\end{equation}
before imposing the restrictions from $c',\theta$.
The equation reads $\sum_i\sigma_i/z_i=0$, with
$z_i=t_i$ in the first case and $z_i=At_i+\zeta_0 u$ in
the second. The latter is nonzero with norm $A Q(t_i,u)$.
Use principal ideals in $\Z$ or in the full quadratic ring
of integers, respectively. Their numbers of prime ideal
factors with multiplicity are at most $2R+O_F(1)$. For fixed
$u$ a given ideal gives $O_F(1)$ choices for $t_i$. For the
quadratic case both embeddings of a generator of the indicated
form have size $O_F(H)$ and their product has absolute value
$\asymp_F H^2$. The ratio of two possible generators is a
unit in a bounded set in both embeddings. There are only
boundedly many such units.

For each prime ideal the maximum valuation among the
denominators must be attained at least twice, by taking
valuations of the reciprocal sum. At each positive level
of the valuation assign the prime ideal to the subset of
indices reaching that level. We have represented each
$(z_i)$ as a product $\prod_{S\ni i}D_S$ of ideals indexed
by sets $S$ of size at least two. Let $f_i$ count choices
of $t_i$ giving the prescribed product, as a function of its
incident variables $D_S$ alone. The function is bounded and
\[
                \sum f_i\le N(2^{2k})^{2R+O_F(1)}
\]
by assigning each prime factor of a possible denominator
to one of the subsets. The sum of $\prod_i f_i$ over all
the variables is at most $\prod_i\norm{f_i}_2$. In fact,
eliminate one $D_S$ at a time by H\"older with equal
exponents $|S|$, then use $\norm{\cdot}_{|S|}\le\norm{\cdot}_2$
for counting measure. The successive $\ell^2$ norms compose.
This gives \eqref{eq:exact}. There are
$O(H C_1 e^{O_F(R)})$ choices of $u,c',\theta$, so
\eqref{eq:kR} finishes the proof.
\end{proof}

\subsect{Conclusion of Theorem~\ref{th:ex}}
We have $q'\ll HC_1$, $N^k\ge e^{kV/2}\ge X^8$ and
$X^{\kappa/2}/2\le HC_1\le X^4$.
Use concavity on the first moment in \eqref{eq:En} after
taking the $2k^2$-th root in \eqref{eq:bil}. This gives
\begin{equation}\label{eq:Dmean}
 \frac1{HC_1}\sum_{u,c',\theta}\frac{\cD_{j,r'}}{N^2}
 \ll e^{O(R)}
           \left(\frac{e^{2\eta L}}{HC_1}\right)^{1/(2k^2)}.
\end{equation}
Take $\eta=\kappa/32$. Sum \eqref{eq:DS} by Cauchy--Schwarz,
using \eqref{eq:Njs} and \eqref{eq:Dmean}. The possible
classes of $p$ modulo $u_0$ cost at most $\exp(O_F(R))$,
and $HC_1\cdot PH=MD$. The relative contribution of all
the retained terms is thus
\[
      \ll L^{O(1)} e^{O(R)}
       \left(X^{-\kappa/8}+\exp\{-\kappa L/(20 k^2)\}\right).
\]
Choose $\epsilon_0$ small enough to absorb $e^{O(R)}$,
then $C$ large enough to absorb all fixed powers of $L$
here and in the discarded terms. Since $k\asymp L/V$ and
$R\asymp\epsilon_0 V^2/L$, this proves \eqref{eq:ex}.

\section{Products with a small part on one side}\label{sec:middle}

We begin the proof of Theorem~\ref{th:inside}. In
Sections~\ref{sec:middle}--\ref{sec:ends} put
\[
  \kappa=1/200,\qquad T=\ell+B,\qquad V=C_3\sqrt{LT},
   \qquad y_1=X^{\kappa/8},\qquad H_0=\lceil e^{40T}\rceil ,
\]
where $C_3$ is a sufficiently large constant. Recall $T=o(L)$.
We first suppose $m,d>X^\kappa$. Since $|E_{I'}(k,z)|\le1$,
the products $md<XL^{-10}$ cost $O(XL^{-9})$ in total
by Lemma~\ref{lem:weights}. Partition the other pairs into
$O(LT)$ dyadic rectangles $m\sim M,d\sim D$ with individual
cutoffs and with
\[
                      X/(4L^{10})\le K=MD\le Xe^B.
\]
We may start the dyadic intervals at $X^\kappa$.

\subsect{Fourier expansion}
Let the integers in $I'$ be $U_0+1,\ldots,U_1$. For a
nonempty interval write the discrepancy as the difference
of the sawtooth $x-\lfloor x\rfloor-1/2$ at the arguments
$(U_i-z)/(md)$, $i=0,1$. Use Vaaler's approximation \cite{Vaaler}
of degree $H_0$, in the form given in the proof of
\cite[Lemma~5.1]{Kus}. The polynomial has mean zero and Fourier
coefficients $O(1/|h|)$ at $0<|h|\le H_0$. The pointwise
error is bounded by the Fej\'er kernel of mean one and degree
$H_0$ divided by $2(H_0+1)$. At integers take the limit from the
right, which gives the value $-1/2$ of our sawtooth.
For that bound remove the weights
by absolute values \emph{before} expanding the kernel. Retain
the restrictions on $m,d$. The constant terms cost $O(K/H_0)$
by Lemma~\ref{lem:weights}. This also bounds the cost of the
constant terms if we keep only part of the rectangle.

Here are two separation estimates used for the other terms.
An interval condition on $md$ separates at cost $O(L)$ in
the sum of the moduli of the coefficients. For a single
inequality, compare $m$ and the endpoint divided by $d$ by
their ranks in a common ordered list, assigning equal ranks
to ties. Expand the comparison on a cycle larger than twice
the number of ranks, using the geometric series. Take a
difference for an interval. Also, on a dyadic rectangle the
factor $e(h U_i/(md))$ separates at cost
$O((1+|h|X/K)^2)$ by partial summation in both variables.
Indeed the first derivatives in the scaled variables are
$O(|h|X/K)$ and the mixed derivative is
$O(|h|X/K+(|h|X/K)^2)$. The resulting interval restrictions
are absorbed in the individual coefficients. Including all
nonzero frequencies with their coefficients costs
\begin{equation}\label{eq:cost}
            \ll L\log(2H_0)(1+H_0 X/K)^2\ll e^{120T}.
\end{equation}

If $m$ or $d$ has a divisor in $[e^V,X^{\kappa/4}]$,
separate these cases disjointly and apply Theorem~\ref{th:ex},
interchanging sides when necessary. We have $H_0<K$ and
$V\le\kappa L/16$ eventually. Its saving
$\exp(-c_1 C_3^2 T)$ absorbs \eqref{eq:cost}. Including the
constant terms, these pairs cost $O(XL^{-20})$ per rectangle.

\subsect{One sieve for a whole product range}
Factor the remaining pairs uniquely as
\[
             m=sU,\qquad d=tW,\qquad q=UW ,
\]
where the prime factors of $st$ are $\le y_1$ and those of
$q$ are $>y_1$. We have $s,t<e^V$, for otherwise multiplying
prime factors up to the first crossing of $e^V$ would give
a divisor in the excluded range. In this section we treat
\begin{equation}\label{eq:small}
                         \min(s,t)<e^{2000T}.
\end{equation}
We will use absolute values, grouping by a dyadic interval
$k=md\sim K_1$ for the product alone. For each fixed $s,t$
write $w_0=st$. There are $O_\kappa(1)$ factorizations
$q=UW$ since $q$ has boundedly many prime factors. Also
$\rho(k)\ll_{F,\kappa}w(w_0)$. There are
$O_\kappa(K_1/(w_0 L))$ choices for $q\sim K_1/w_0$.
Indeed $q=X^{1+o(1)}$, so remove a prime factor exceeding
$y_1$, use the Chebyshev bound for it and sum the reciprocals
of the remaining products. That sum is bounded by
$\prod_{y_1<p\le X^2}(1-1/p)^{-1}\ll_\kappa1$.

If $K_1\le X$, bounding each discrepancy by one gives
$O(K_1 w(w_0)/(w_0 L))$ at these $s,t$. If $K_1>X$,
the reference term costs $O(X w(w_0)/(w_0 L))$. To count
actual incidences in the latter case apply \eqref{eq:rep}
to $k\mid F(n)$ with $n\in I'$. The boxes of
Section~\ref{sec:roots} have total volume $O(X)$. Impose
$w_0\mid Q(v)$ and sieve $Q(v)$ by the good split primes
up to $X^{1/v_0}\le y_1$ outside $w_0$. Use
Lemma~\ref{lem:sieve} with $\eta=10^{-5}$ and $v_0$ fixed
large enough, then Lemma~\ref{lem:box}. By independence of
the local conditions the count is
\begin{align}
 &\ll X g(w_0)
       \prod_{\substack{p\in\cP(X^{1/v_0})\\p\nmid w_0}}
               (1-g(p))+X^{0.8+4\eta+o(1)}
       \notag\\
 &\ll \frac X L \frac{w(w_0)}{w_0}
           \prod_{\substack{p\mid w_0\\p\notin\cB}}
                    (1-g(p))^{-1}+X^{0.81}.                      \label{eq:sieved}
\end{align}
The error uses at most $X^\eta$ sieve terms, each of modulus
$\le w_0 X^\eta$ with at most $(w_0 X^\eta)^3$ classes.
The prime factors omitted from the sieve because they divide
$w_0$ are accounted for in the displayed product.

For $w_*(j)=w(j)\prod_{p\mid j,\,p\notin\cB}(1-g(p))^{-1}$
we have $w_*(ij)\le w_*(i)w_*(j)$ and
$\sum_{j\le Z} w_*(j)/j\ll\log(2Z)$ by \eqref{eq:mert},
since $w_*(p)=2+O(1/p)$ at split primes. Thus over
\eqref{eq:small}, $s,t<e^V$, the sum of $w_*(st)/(st)$
is $O(TV)$. The errors of \eqref{eq:sieved} are summed
over $X^{o(1)}$ pairs. Finally
$\sum_{K_1}\min(K_1,X)\ll X(1+B)$, so the cost is
\[
       \ll X(1+B)TV/L
          \ll X(1+B)T^{3/2}/\sqrt L .
\]
This is where using all the factorizations of a given
product together saves a sum over the possible sizes of $m$.

\section{A fourth moment under column translations}\label{sec:shear}

It remains in the range $m,d>X^\kappa$ to treat
$\min(s,t)\ge e^{2000T}$ with $s,t<e^V$.
Use the dyadic rectangles and Fourier expansion of
Section~\ref{sec:middle} and subdivide once more,
$s\sim A_1$, $t\sim B_1$. Put
\[
             S=A_1B_1,\qquad Y_1=K/S.
\]
Then $S=X^{o(1)}$, $q\asymp Y_1=X^{1+o(1)}$.
For $q$ and a root $0\le n_0<q$ fix a representative
\eqref{eq:rep}. The choices of $U,W$ for each such pair
have bounded multiplicity. Write the lifts modulo $qst$ as
$n_0+q z_0$ with $z_0\bmod st$ and
$B_{st}(\gamma,z_0)=1$. This is exact by \eqref{eq:translate}.

For each $0<|h|\le H_0$ define on \emph{all} matrices
$\gamma$ of determinant one the complex matrix
\[
   C_\gamma(s,i;t,j)=
      \sum_{\substack{z_0\bmod st\\ z_0\equiv i\bmod s\\
                            z_0\equiv j\bmod t}}
                  B_{st}(\gamma,z_0)e_{st}(hz_0).
\]
Here the row indices are $(s,i\bmod s)$ and the column
indices $(t,j\bmod t)$ in the indicated dyadic intervals
and with $\min(s,t)\ge e^{2000T}$. In particular the entry
retains all possible lifts when $(s,t)>1$. A nonzero
entry requires $B_s(\gamma,i)=B_t(\gamma,j)=1$. Thus
there are $O(A_1)$ active rows and $O(B_1)$ active columns
by Lemma~\ref{lem:weights} and \eqref{eq:Bj}.

\begin{lem}\label{lem:trace}
Let $\cT(\gamma)=\tr((C_\gamma C_\gamma^*)^2)$. In each
of the boxes of Section~\ref{sec:roots} for the representatives
of $q,n_0$,
\begin{equation}\label{eq:fourth}
      \sum_\gamma\cT(\gamma)
          \ll Y_1 S(A_1+B_1)L^{21}+X^{0.85}.
\end{equation}
\end{lem}

\begin{proof}
Expand the trace over rectangles $s,s',t,t'$, summing also
over their four local labels. For a fixed rectangle this is
a function of $\gamma$ modulo
$a\lcm(s,s')\lcm(t,t')$. Its modulus is bounded by
\begin{equation}\label{eq:rect}
              \ll_F\tau(s)^2\tau(s')^2\tau(t)^2\tau(t')^2
\end{equation}
by \eqref{eq:Bj}, as four lifts determine all the labels.
Apply Lemma~\ref{lem:box} to each class. The total error
is $O(X^{0.85})$ since the number of rectangles, their
moduli and the bounds in \eqref{eq:rect} are all $X^{o(1)}$.

For the volume term, take the uniform average over the
finite group. Translation $z\mapsto z+av$ permutes each
set of row and column labels by $-1$ and multiplies the
corresponding entry by $e_{st}(-h)$. The contribution of a
rectangle is therefore multiplied by
\[
                 e\left(-h\left(\frac1s-\frac1{s'}\right)
                              \left(\frac1t-\frac1{t'}\right)\right)
\]
without changing its average. The argument of $e$ has absolute
value strictly less than one by the lower limits on $s,t$
and the frequency limit. The average vanishes unless $s=s'$
or $t=t'$. Sum \eqref{eq:rect} on these two diagonals, using
$\sum_{n\le x}\tau(n)^j\ll_j x(\log(2x))^{2^j-1}$ for
$j=2,4$. For example, $\tau(n)^j\le\tau_{2^j}(n)$ with
$\tau_k$ the ordered $k$-fold divisor function. At a prime
power the inequality follows by taking successive ratios
and using $(1+x)^j\le1+(2^j-1)x$ on $[0,1]$.
This gives \eqref{eq:fourth}.
\end{proof}

For the chosen representative the other factor in
$e_{qst}(h(n_0+q z_0))$ is $e(h n_0/(qst))$. Combine it
with the phase from the endpoint. Here $n_0<q\ll X$ since
$S\gg e^{4000T}$ and $K\le Xe^B$. The cost of the same
two partial summations in $s,t$, with $q,n_0,U,W$ fixed,
satisfies \eqref{eq:cost} up to an absolute factor.
The product restrictions also separate as there.
All individual restrictions can now be imposed on rows
or columns. In a row read the coefficient on $sU$ at
$n_0+qi\bmod sU$, since $U\mid q$, and in a column use
$n_0+qj\bmod tW$. One can set unwanted labels to zero.
For the positive error kernel use the corresponding supports
with the coefficients removed.

The operator norm of $C_\gamma$ is at most
$\cT(\gamma)^{1/4}$. The separated sum therefore has modulus
$\ll\sqrt S\,\cT(\gamma)^{1/4}$ for fixed $q,n_0,U,W$.
Only now do we enlarge the sum to all matrices in the boxes.
By H\"older and \eqref{eq:fourth}, before paying for the
separations the bound is
\begin{align*}
 &\ll \sqrt S\,Y_1^{3/4}
            \left(Y_1 S(A_1+B_1)L^{21}+X^{0.85}\right)^{1/4}\\
 &\ll K L^6\min(A_1,B_1)^{-1/4}+X^{0.98}.
\end{align*}
The saving $O(e^{-500T})$ in the first term absorbs
\eqref{eq:cost}, the factor $e^B$ in the bound for $K$
and all the dyadic subdivisions. For the second term
$e^{120T}=X^{o(1)}$. Including the constant terms from
Section~\ref{sec:middle}, this part costs $O(XL^{-8})$.

\section{When one variable is at most \texorpdfstring{$X^{1/200}$}{X to the 1/200}}\label{sec:ends}

Here a second moment after translation suffices. We record
the calculation also for use near the threshold. For functions
$b_d(j),b_e(j)$ periodic modulo $d,e$ respectively write
$\av_j$ for the average over a period, and put $g_0=(d,e)$.
The correlation
\[
           C(v')=\av_j b_d(j)\ov{b_e(j+v')}
\]
has period $g_0$ and mean $(\av b_d)\ov{(\av b_e)}$.
Both statements follow by translating $j$ and averaging over
a common multiple of the periods. If the functions have
modulus at most one with at most $w(d),w(e)$ active classes,
then
\begin{equation}\label{eq:corr}
         \sum_{v'\bmod g_0}|C(v')|
                \le g_0\,\frac{w(d)w(e)}{de}
\end{equation}
by applying the same calculation to their absolute values.

Take $d\le X^\kappa$, $m\sim M$ with $M\ge X^{1-2\kappa}$,
$m\le Y_0$. Smaller $m$ here give only products below
$XL^{-10}$ at large $X$. We may take the whole prefix in $d$
under the product limit since the total absolute cost of
those small products has already been bounded. Put
\[
       H_1=X/M,\qquad J_1=\lceil 3H_1\rceil,\qquad
       D_1=\min(X^\kappa,H_1e^B).
\]
Choose a representative of every root $0\le n_0<m$.
On all matrices in the boxes for these representatives set
\[
 b_d(\gamma,j)=B_d(\gamma,j)\,
          \beta(d,n_\gamma+jq_\gamma\bmod d),\qquad
 \mu_d(\gamma)=\av_j b_d(\gamma,j),
\]
putting the value zero for a nonintegral $n_\gamma$ or an
undefined label. This expression depends only on
$\gamma\bmod 2ad$ and translation $z\mapsto z+av$ shifts $j$
by one, including in the label. By \eqref{eq:translate}
the sum in $j$ on a chosen representative counts the exact
lifts, with reference $\#(I'\cap\Z)\mu_d(\gamma)/m$.
The number of $j$ in the interval giving $n_0+mj\in I'$
differs from $\#(I'\cap\Z)/m$ by at most one.
Since $|\mu_d|\le w(d)/d$, the total correction in this
dyadic interval is $O(M\log(2D_1))$.

It is enough to sum over the chosen representatives the
maximum of
\[
             \left|\sum_{j\in U,\,d\in V'}
                     (b_d(\gamma,j)-\mu_d(\gamma))\right|
\]
over intervals $U\subset[0,J_1)$ and prefixes
$V'\subset[1,D_1]$. Bound its second moment on the full
boxes. For a fixed rectangle use Lemma~\ref{lem:box} on
each pair $d,e\in V'$ with modulus $2a\lcm(d,e)$.
In the volume term insert a uniform translation by $av$
times an integer modulo this modulus. For any starting
matrix this gives the correlation above. Summing over
$j,j'\in U$ subtracts the mean term exactly. For each
fixed $j$, the counts of $j'-j$ in classes modulo $g_0$
differ from $|U|/g_0$ by at most one. Hence the bound for
the translated pair is $|U|g_0w(d)w(e)/(de)$ by
\eqref{eq:corr}. Here and below $|U|$ counts integers.
We have
\[
        \sum_{d,e\le D_1}\frac{(d,e)w(d)w(e)}{de}
             \ll \log^4(2D_1)
\]
by bounding $(d,e)$ by the sum of its divisors, using
$w(gh)\le w(g)w(h)$ and
$\sum_{g\le D_1}w(g)^2/g\ll\log^2(2D_1)$ from
\eqref{eq:mert}.

Use dyadic grids on both integer sets, padded by zeros to
powers of two. At any pair of levels the total second moment
of all cells is
\[
           \ll M J_1\log^4(2D_1)+M^{0.8}D_1^8 J_1^2
                 \ll M J_1\log^4(2D_1).
\]
Indeed there are $O(D_1^6)$ classes per pair $d,e$, and
the sum of $|U|^2$ over disjoint intervals is at most $J_1^2$.
The inequalities use $M\ge X^{1-2\kappa}$, $D_1\le X^\kappa$
and $J_1\ll X^{2\kappa}$. Each rectangle in the maximum
uses at most four cells per pair of levels.
Cauchy--Schwarz on these cells and summation over levels
cost $O(\log^2(2J_1)\log^2(2D_1))$ in the second moment.
Cauchy--Schwarz on the $O(M)$ chosen representatives gives
a total, including the rounding cost, of
\[
              \ll M\sqrt{H_1}\log(2H_1)\log^3(2D_1).
\]
Summing geometrically from $H_1\ge L^{10}$ gives
$\ll X L^{-5}\ell(1+B+\ell)^3$, which is absorbed in
\eqref{eq:inside}. The other end follows by symmetry.
This proves Theorem~\ref{th:inside}.

\section{Rows near the individual limit}\label{sec:division}

We turn to Theorem~\ref{th:row}. Throughout the remaining
sections until the final deductions we use
\[
  0\le t\le1,\qquad \ell\le B\le L/\ell^4,\qquad Y=XL^{-t},
       \qquad \delta=\frac{\log B}\ell,\quad u=u_t(\delta).
\]
Here $1+c_8\le u\le2$ for an absolute $c_8>0$, as is clear
from \eqref{eq:saddle} since $I_0(2)<r$. Put
\begin{equation}\label{eq:Mu}
  x=2^{1/u-1},\qquad M_u=\frac{B^{2^u-1}}{K_u},\qquad
        A_t(B)= L^{x-1-t(1-1/u)} M_u^{1/u}.
\end{equation}
The parts $m>Y_0$ and $d>Y_0$ are disjoint under the product
limit. By symmetry, Theorem~\ref{th:inside} and $B\ge\ell$,
it is enough for the upper bounds to show
\begin{equation}\label{eq:edge}
    \frac1X\sum_{Y_0<m\le Y}
       \left|\sum_{d\le Xe^B/m}\beta_d E(md)\right|
                       \ll_F A_t(B)
\end{equation}
uniformly in $|\beta_d|\le1$.

Use dyadic intervals $m\sim M$ with cutoffs so that
\begin{equation}\label{eq:scales}
       L^t\le H=X/M\le2 L^{10},\qquad
       D_m=Xe^B/m\le D_*=2L^{10}e^B .
\end{equation}
All $d$ here are below $Y$. Fix $\eta=10^{-5}$ and a large
constant $v_0$ as in Lemma~\ref{lem:sieve}. In subscripts
and exponents we use $v'$ for a scalar parameter to distinguish
it from a column $v$. Try successively
\[
 v'=v_0,2v_0,4v_0,\ldots,\qquad y=X^{1/v'},\qquad
 l=l_y(m)=\prod_{\substack{p^\nu\parallel m\\p\in\cP(y)}}p^\nu
\]
up to and including the first $v'\ge\ell^2$. Use the first
choice with $l\le X^\eta$. Thus $y>D_*$ and
\begin{equation}\label{eq:lq}
   m=lq,\qquad p\nmid q\ (p\in\cP(y)),\qquad R=2^{\omega(l)},
       \qquad V_y=\prod_{p\in\cP(y)}(1-g(p))\asymp v'/L .
\end{equation}
The last comparison follows from \eqref{eq:g} and \eqref{eq:mert}.
Write $d=o d'$ where $o$ contains all prime powers of $d$
supported on primes of $l$, so $(d',l)=1$. In particular
$o$ need not be a divisor of $l$.

\subsect{Three removals}
For fixed $h\le X^\eta$ and $d\le D_*$ we have
\begin{equation}\label{eq:exception}
 \sum_{\substack{m\sim M\\h\mid m}}
    \left(\#\{n\in I:md\mid F(n)\}+\frac{X_I\rho(md)}{md}\right)
   \ll X\frac{w(h)w(d)}{hd}+X^{0.8}(hd)^3 .
\end{equation}
For the reference use Lemma~\ref{lem:weights}. For the first
count inject the incidences for the product $k=md$ into
the boxes of Section~\ref{sec:roots}. They have volume
$O(X)$ and $k\asymp Md=X^{1+o(1)}$. Impose $hd\mid k$
with density $g(hd)$, using at most $(hd)^3$ classes.
This proves \eqref{eq:exception} with no condition on $(h,d)$.

The following exclusions now cost $O(XL^{-20})$ in total
before normalization. In summing \eqref{eq:exception} over
all possible $h,d$ the box errors cost
$X^{0.8+4\eta+o(1)}$.
\begin{enumerate}
\item If no choice of $y$ works, at the last $y$ multiply
prime factors of $l_y(m)$ until the product $h$ first exceeds
$X^{\eta/2}$. Then $h\le X^\eta$. In the harmonic sum
of $w(h)/h$ over such $h$, insert $h^{1/\log y}$ at a gain
$e^{-\eta v'/2}$. The weighted Euler product is $O(\log y)$
since the additional logarithmic cost is
$O(1+\sum_{p\le y}(\log p)/(p\log y))=O(1)$.
Also $\sum_{d\le D_*}w(d)/d\ll B$.
\item If $\omega(l)>100\ell$, take the product of
$k_0=\lfloor100\ell\rfloor$ of its distinct primes. The
corresponding harmonic sum for $h$ is bounded by
$(\ell+O_F(1))^{k_0}/k_0!\ll L^{-100}$.
\item If $o>L^{100}$ then $\rad(o)\mid m$, where $\rad(o)$
denotes the product of distinct prime divisors. Use
$h=\rad(o)$, $d=o d'$. The $d'$ sum costs $O(B)$ and
\[
   \sum_{o>L^{100}}\frac{w(o)w(\rad(o))}{o\,\rad(o)}
                  \ll L^{-50},
\]
since the complete series with an extra $\sqrt o$ has
local factors $1+O_F(p^{-3/2})$.
\end{enumerate}

\subsect{Paying for a later choice}
For an upper bound we may relax the requirement that the
previous choices failed, once the row has been put inside
an absolute value. For $v'>v_0$ retain one of two conditions,
summing the bounds for both. Either
\begin{equation}\label{eq:late}
       l>X^{\eta/2},\qquad\text{or}\qquad
       h\mid q,\quad \Omega(h)=\lfloor\eta v'/8\rfloor,
                  \quad p\mid h\ \Longrightarrow\ y<p\le y^2 .
\end{equation}
Indeed, if the first fails, the part of $q$ from the
previous band exceeds $X^{\eta/2}$. We may take $h$ supported
on good split primes. Each such $h$ is $\le X^{\eta/4}$, and
\begin{equation}\label{eq:later}
                      \sum_h g(h)\ll_F e^{-c_5\eta v'}
\end{equation}
for an absolute $c_5>0$, by inserting $2^{\Omega(h)}$
in the product over this band and using \eqref{eq:g} and
\eqref{eq:mert}. Where no such condition is needed, use
$h=1$. The first alternative will be summed by the weight
$l^{1/\log y}$.

\subsect{An exact progression for each root}
Fix $l,o$ as retained above. Separate the roots $0\le n_0<q$
of $F$ modulo $q$, using \eqref{eq:rep}. Write
\[
 \begin{split}
       l_1&=lo,\qquad D=D_m/o,\qquad
       J=\{j\in\Z:n_0+qj\in I\},\\
       Y_j&=\sum_{\substack{d'\le D\\(d',l)=1}}
                        \beta_{od'}B_{d'}(\gamma,j),\qquad
       Z_j=\sum_{\substack{d'\le D\\(d',l)=1}}B_{d'}(\gamma,j).
 \end{split}
\]
The bar on a sequence below means a time average over a
common period, written also as $\av_j$. The contribution at
this $o,n_0$ is exactly
\begin{equation}\label{eq:row}
       \sum_{j\in J} B_{l_1}(\gamma,j)Y_j
                    -\frac{X_I R}{q l_1}\,\overline Y .
\end{equation}
In fact $md=q l_1 d'$, and a lift of the root of $q$
is specified by a residue $j\bmod l_1d'$. The event that
it is a root is $B_{l_1}B_{d'}=1$ by \eqref{eq:translate}.
The periods are coprime. There are exactly $R$ positions
modulo $l_1$ for the first event since $(q,l)=1$.
This also gives the reference when $q$ and $d'$ have
common factors. We may sum the absolute values in
\eqref{eq:row} over $o$ and the roots of $q$. Crucially,
the $R$ positions are still together in each absolute value.

We have $|J|=X_I/q+O(1)\ll Hl$ and
$|\overline Y|\le\overline Z\ll B$ by \eqref{eq:Bj} and
Lemma~\ref{lem:weights}. Replacing $X_I/q$ by $|J|$ in
\eqref{eq:row} therefore costs $O(RB/l_1)$ per representative.

\section{Comparison with independent local matrices}\label{sec:transfer}

The counts in \eqref{eq:row} can have large fluctuations.
We describe precisely which averages can be estimated by
replacing the integral matrix by independent local matrices.

\subsect{The finite model}
Use the form $Q$ of the box and take independent uniform
matrices of determinant one modulo sufficiently high powers
of each prime under consideration. For the upper bound
condition at the primes of $2a$ on
\begin{equation}\label{eq:bad}
                 \br vz\equiv b\bmod 2a,\qquad
                 Q(z)\equiv0\bmod a .
\end{equation}
These conditions have fixed positive probability in every
box that contains a representative. They are invariant under
$z\mapsto z+ajv$. We can use the whole set of classes in
\eqref{eq:bad}. In the lower bound we instead fix the identity
class modulo $2a$ for $Q=[1,b,ac]$, using only observations
at good primes. In both cases also condition on
\begin{equation}\label{eq:avoid}
                         p\nmid Q(v)\quad(p\in\cP(y)).
\end{equation}
The latter event has probability $V_y$. Write $\E$ for
the resulting conditional expectation. All averages can be
taken in finite groups since only finitely many valuations,
each to finite precision, will be observed. Reduction of a
uniform matrix to a lower power remains uniform, by lifting
its primitive first column and then a completion.

At the primes of $l$ retain the full matrix modulo $l_1$.
It supplies the positions of $B_{l_1}$. Outside $l$, at any
one or two times $j$, record for every $p\le D_*$ the valuation
of $Q(z+ajv)/a$ capped at $\lfloor\log D_*/\log p\rfloor$.
At the primes of $2a$ take the additional precision for
division by $a$. The conditions \eqref{eq:bad} make this
division integral. These observations determine all the
$Y_j,Z_j$ under consideration. Time averages use the same
data averaged over the times, with the local matrices held
fixed. In particular a product of two such averages uses
two times with the same matrices.

\subsect{Real boxes}
For each $l$ take the boxes of Section~\ref{sec:roots} at
scale $M/l$, with $q=Q(v)$ restricted to the required interval
and $n_\gamma\in[0,q)$. Impose the lower and upper individual
limits on $lq$. Divide the three real coordinates $t_1,u_1,h_1$
of $v=(t_1,u_1)$, $z=(h_1,k_1)$ by $\sqrt{M/l}$ and use
cubes of side $X^{-1/50}$. In the interior cubes $J$ and
the set $d'\le D_m/o$ can be held fixed. Here are bounds for
the omitted boundary. The possible cuts on $Q(v)$ include
all product limits $lQ(v)d\le Xe^B$, $d\le D_*$. They are
radial cuts with bounded area in the normalized coordinates
since $Q(v)\asymp M/l$ near the relevant surfaces. For the
cuts on $n_\gamma+jQ(v)$ use
\begin{equation}\label{eq:crossreal}
       \br vz=2Q(v)h_1/t_1+B_0+2C_0u_1/t_1 .
\end{equation}
This is affine in $h_1$, with derivative bounded away from
zero after normalizing the value by $M/l$ and the coordinates
as above. There are $O(Hl)$ possible $j$, and the graphs
have slopes $O_F(1+Hl)$ near the box. Altogether the boundary
cubes have relative volume $\ll X^{-1/50+3\eta+o(1)}$.
Each matrix costs $O_F(X^{\eta+o(1)})$ even if we use $|J|$
times $D_*$ and the reference directly. We can sum over
$l\le X^\eta$, $o\le L^{100}$ without imposing the sieve or
the optional $h$ condition here. Lemma~\ref{lem:box} at
modulus one bounds the total boundary cost by $O_F(X^{0.995})$,
including all box errors for $O_F(X^{3/50})$ cubes per $l$.
In the lower bound we will use a whole inner box with fixed
tests and no boundary error.

\begin{lem}\label{lem:transfer}
On an interior cube, or a fixed inner box, impose the specified
conditions at $2a$, \eqref{eq:avoid}, and if required $h\mid Q(v)$
as in \eqref{eq:late}. Let $P$ be a nonnegative test of the
following kind.
\begin{itemize}
\item Given $\gamma\bmod l_1$, it is a sum of at most $L^{300}$
terms, each of modulus at most $L^{200}$ and depending only
on the observations outside $l$ at at most two specified
times. Averages over the times are allowed.
\item A term may instead be $Z_j$ or $Z_j\ind_{Z_j>T'}$
for $0<T'\le L^{100}$, multiplied by a coefficient of
modulus at most $L^{200}$ fixed given $\gamma\bmod l_1$.
Time averages of these terms are allowed as well.
\end{itemize}
The sum of $P$ over the integral matrices is between constant
multiples of
\begin{equation}\label{eq:trans}
                   \cV\,g(h)V_y\,\E P
\end{equation}
up to additive errors. For the full set of cubes and parameters
used in the upper bound, the sum of absolute errors is
$O_F(XL^{-20})$. For the lower bound on a fixed inner box of
volume $\asymp Y/l$ the error is $O_F((Y/l)L^{-20})$ for each
$l$. The constants allow for the fixed positive probability
of the conditions at $2a$.
\end{lem}

\begin{proof}
Split the avoidance in \eqref{eq:avoid} into three parts.
At the primes of $l$ fix the class modulo $l_1$ and require
avoidance exactly. At primes in $(D_*,y]$ outside $l$ use
Lemma~\ref{lem:sieve}. Multiply the \emph{whole nonnegative}
test, with the remaining avoidance, by each bounding
polynomial before expanding. This point permits signs in the
expansion of $P$. The sieve variables just introduced and
the condition on $h$ are disjoint from all other data.
Thus in the uniform local averages each of the two sieve
polynomials factors out, with expectation between one half
and twice the exact density on its primes. The factor for
$h$ is $g(h)$.

It remains to transfer the observations and the avoidance
outside $l$ at primes $p\le D_*$. Include all bad primes
directly. At every remaining prime record also the indicator
$p\mid Q(v)$ if $p$ is split. Call that prime active if
any entry in its record is nonzero. Before conditioning
on avoidance at these primes, the sum of the probabilities
of activity is $O_F(\ell)$. Indeed each column $z+ajv$
is primitive uniform before that conditioning, as is $v$.
The prime records are independent.

For a function of the records of modulus at most $L^{200}$,
including the required avoidance, expand by finite differences,
using the zero record at every prime outside the chosen
subset. A term on $k$ primes has size at most $2^k L^{200}$
and vanishes unless all $k$ are active. If necessary extend
the function to impossible records with the same bound.
Truncate at $K_0=\lfloor\ell^2\rfloor$. With $N_0$ active
primes, the expansion is exact for $N_0\le K_0$ and the error
otherwise is at most
\[
                2 L^{200}3^{K_0}\binom{N_0}{K_0}.
\]
Indeed $\binom{N_0}k\le\binom{N_0}{K_0}\binom{K_0}k$
for $k\le K_0\le N_0$. Transfer also this majorant, which
uses only subsets of size $K_0$. Its uniform mean is
$\ll_F e^{-c_6 K_0\log\ell}$ by the bound
$(O_F(\ell))^{K_0}/K_0!$ for the binomial moment.
For the error with a signed sieve polynomial, the same
argument can be made with the positive upper polynomial
and the positive difference of the two polynomials. Both
are pointwise nonnegative and have the same upper bound for
the mean up to a constant. This keeps the avoidance density
on the primes above $D_*$ in the volume error.

For a linear $Z_j$ expand the sum over $d'$. Impose
$B_{d'}(\gamma,j)$ exactly and take avoidance at primes of
$d'$ exactly, applying the finite differences only at the
remaining primes. The additional factor in the error in
the mean is $O_F(w(d')/d')$ by the local direction counts
and the fixed cost at $2a$. Its sum is $O_F(B)$.
Subtracting the bounded test $Z_j\ind_{Z_j\le T'}$ gives
the stated extension. Uniformity in the times permits all
the indicated averages.

For clarity, the modulus from the records on $K_0$ primes,
the fixed bad primes to their required precision, and a
possible $d'$ is at most $O_F(D_*^{K_0+O_F(1)})=X^{o(1)}$,
as is the number of such expansions. Here
$\log D_*\ll B$ and $K_0 B\ll L/\ell^2$. With $l_1$, $h$ and
the larger sieve modulus included, every modulus is at most
$X^{3\eta+o(1)}$. Lemma~\ref{lem:box} has error $O_F(X^{0.8})$
per class, with at most $X^{9\eta+o(1)}$ classes per term.
There are at most $X^{3\eta+o(1)}$ choices of $l,h$ and
sieve monomial together. Even counting the classes modulo
$l_1$ separately and allowing the time indices in the box,
$X^{3/50+25\eta+o(1)}$ bounds the total multiplier of the
box error, including the cubes and sizes of coefficients.
This gives a power saving also for a single $l$.
The errors in the local means sum with weights
$\ll \cV g(h)$ times a fixed logarithmic power, since we
sum the class densities at $l_1$, and the unobserved sieve
variables separate. Use $\sum_l 1/l\ll L$ and
\eqref{eq:later}. The exponential decay in $K_0\log\ell$
absorbs every such power. This proves the claimed errors.
\end{proof}

\section{A fractional moment at a single time}\label{sec:tilt}

Work in the conditional model of Section~\ref{sec:transfer}.
In the upper bound we use \eqref{eq:bad}. Write
\[
  D_0(j)=\prod_{\substack{p\le D_*\\p\nmid l}}(1+\nu_p(j)),
\]
where $\nu_p(j)$ is the capped valuation observed at $j$.
Thus $Z_j\le D_0(j)$. At a good split prime in this product
there are two isotropic directions, and $Q(v)$ is a unit.
Consequently $Q(z+ajv)$ vanishes in exactly two classes of
$j$ modulo every relevant $p^i$. Translation of the matrix
preserves the model, so
\begin{equation}\label{eq:tails}
               \Prob(\nu_p(j)\ge i)=2/p^i
\end{equation}
up to the cap. There is no contribution at inert primes.
At a fixed bad prime the bound is $O_F(p^{-i})$ by counting
directions, allowing the fixed cost of the conditioning and
of the factor $a$. The good primes are independent, and
independent of the collection of bad primes.

\subsect{A weight on the observed primes}
For $\cW_j=\prod_{\nu_p(j)>0}(1+4/(p-1))$ we will need the
following weighted estimates. The weight arises from projecting
onto frequencies of a specified denominator.

\begin{lem}\label{lem:concentration}
For every $T'>0$, uniformly in the parameters of
Section~\ref{sec:division} and in $j$,
\begin{align}
  \E[\cW_j\min(D_0(j),T')^2]&\ll_F (T')^{2-u}M_u,\notag\\
  \E[\cW_j D_0(j)\ind_{D_0(j)>T'}]&\ll_F (T')^{1-u}M_u .
                                                               \label{eq:trunc}
\end{align}
The bounds also hold with just the good primes in $D_0,\cW$,
including with the identity class fixed at $2a$.
\end{lem}

\begin{proof}
Write $D_0=D_0(j)$, $\cW=\cW_j$. By \eqref{eq:tails}
\[
        \E[\cW D_0^u]
          \ll_F\prod_{\substack{p\in\cP(D_*)\\p\nmid l}}
                 \left(1+\frac{2(2^u-1)}p+O_F(p^{-2})\right)
          \ll_F B^{2^u-1}.
\]
The extra factor in $\cW$ affects the local expectation
by $O_F(p^{-2})$ since it occurs with probability $O(1/p)$.

For \eqref{eq:trunc} use the measure with density
$\cW D_0^u/\E[\cW D_0^u]$. Independence across the good
primes persists. Under this measure the logarithm of each
local factor of $D_0$ at a good split $p\nmid l$ with
$\ell^2\le p\le\sqrt{D_*}$ is zero with probability $\gg1$
and $\log 2$ with probability $\gg1/p$. The sum of $1/p$
over these primes is $\gg\log B$ by \eqref{eq:mert},
$\omega(l)\le100\ell$ and $\log\log(\ell^2)=o(\log B)$.
For $|s|\le1$ compare two independent copies of each local
logarithm $Z$. In
\[
        1-|\E_{\rm new}e^{isZ}|^2
                      =\E_{\rm new}(1-\cos(s(Z-Z')))
\]
just the two specified values give $\gg s^2/p$. Thus the
characteristic function of $\log D_0$ has modulus
$\ll \exp(-c_9(\log B)s^2)$ on $[-1,1]$.
Any interval of length one has probability $O(1/\sqrt{\log B})$.
Indeed majorize its indicator by a constant times
$(\sin(z/2)/(z/2))^2$ centred at its midpoint, whose Fourier
transform in this convention is supported on $[-1,1]$.

Write $z=\log(D_0/T')$. After extracting the weight
$\cW D_0^u$, the first test divided by $(T')^{2-u}$ is
$e^{(2-u)z}$ for $z<0$ and $e^{-uz}$ for $z\ge0$.
On $z<0$ use the bound one and, when $u<2$, sum over unit
intervals to obtain also $O(1/((2-u)\sqrt{\log B}))$.
Together they give $O(1/K_u)$, including at $u=2$.
The corresponding second test divided by $(T')^{1-u}$
is $\ind_{z>0} e^{-(u-1)z}$. Both tails on $z\ge0$ give
$O(1/\sqrt{\log B})$ uniformly, since $u-1\ge c_8$.
This proves \eqref{eq:trunc}.
\end{proof}

\section{The variance of a sum over all the roots}\label{sec:two}

We now exploit the choice of a single coefficient on each
integer. The $R$ positions modulo $l_1$ with $B_{l_1}=1$
come from independent choices between two roots at each
$p^\nu\parallel l_1$. Label the two positions by fixing an
ordering of the two isotropic directions of $Q$ there.
In the model they are uniform among pairs of residues
modulo $p^\nu$ that are distinct modulo $p$. Indeed
$\SL_2(\Z/p^\nu\Z)$ acts transitively on ordered pairs of
transverse directions. Choose primitive representatives and
scale one by a unit to adjust the determinant. Taking the
preimages of the fixed directions and conditioning on $Q(v)$
a unit leaves the pairs in the affine chart $(aj,1)$, with
$a$ a unit. The pairs are uniform there.

Denote a label by $\xi$ and its position by $x_\xi\bmod l_1$.
For labels $\xi,\xi'$ let $P$ be the product of those
\emph{full prime powers} $p^\nu\parallel l_1$ at which they
differ. Thus $P=1$ for the same label. The first position is
uniform, and for $P>1$ the second is distributed as
\begin{equation}\label{eq:distance}
          x_\xi+(l_1/P)b'\bmod l_1,\qquad
             b'\ \text{uniform in }(\Z/P\Z)^\times
\end{equation}
independently of the first position in the choice of $b'$.
For each fixed $\xi$ and $P$ there is at most one $\xi'$
with this product. All positions are independent of the
data outside $l$.

\begin{lem}\label{lem:pair}
Let $f_j$ be a fixed complex function of the capped valuations
outside $l$ at time $j$, the same function at each $j$.
Assume $|f_j|\le G(D_0(j))$ for every vector of valuations,
where $G$ is nonnegative and nondecreasing. Write
\[
  \overline f=\av_j f_j,\qquad
  A_\xi=\sum_{\substack{j\in J\\j\equiv x_\xi\bmod l_1}} f_j
                           -\frac{|J|}{l_1}\overline f,\qquad
  J_l^*=\prod_{p\mid l}\left(1+\frac{2}{p-1}\right).
\]
Use the translation-invariant model outside $l$, or only good
prime data when the class at $2a$ is fixed. Then
\begin{equation}\label{eq:pair}
     \E\left|\sum_\xi A_\xi\right|^2
       \ll_F \frac{R |J|}{l_1} J_l^*\,
                   \E[\cW_0 G(D_0(0))^2].
\end{equation}
In the good prime version $D_0$ and $\cW_0$ may use just
those primes.
\end{lem}

\begin{proof}
There are three steps. We use symmetries of the local
matrices to compare frequencies of the same denominator,
sum the kernels for those frequencies over all pairs of
positions, and finally estimate the cost of the comparison.

\subsect{Frequencies of the same denominator}
Let $N$ be the product outside $l$ of the prime powers up
to the caps in $D_0$, using just the primes of the model
under consideration. Thus $(N,l_1)=1$. For a character
$\chi$ of $\Z/N\Z$ write
\[
    \widehat f(\chi)=\av_{j\bmod N} f_j\ov{\chi(j)},\qquad
    \Lambda(\chi)=\E|\widehat f(\chi)|^2,\qquad
    \Lambda_s=\sum_{\operatorname{ord}(\chi)=s}\Lambda(\chi).
\]
The order of a character is the denominator of its frequency
in lowest terms. We claim
\begin{equation}\label{eq:orbits}
         \max_{\operatorname{ord}(\chi)=s}\Lambda(\chi)
                              \ll_F \Lambda_s/\varphi(s).
\end{equation}
At every good split prime outside $l$ that occurs in $N$,
$Q(v)$ is a unit. The two ordered positions modulo the
highest power are uniform among pairs distinct modulo the
prime, by the argument at the start of this section. All
lower tests are read by reduction. The local process of
valuations is therefore invariant in law under multiplication
of time by every unit. At inert primes it is identically zero.
At a bad prime we have invariance at least under multiplication
by squares of units. Indeed
$(v,z)\mapsto(\theta v,\theta^{-1}z)$ preserves
\eqref{eq:bad} and the uniform measure, and
\[
       Q(\theta^{-1}z+aj\theta v)
                         =\theta^{-2}Q(z+a\theta^2 j v).
\]
Use the change at one prime at a time with the required
precision, independently of other primes. The index of
squares among units at each prime power is at most four,
since the kernel of squaring has at most four elements.
There are only a fixed number of bad primes. The full unit
group is transitive on characters of a given order, so the
orbits under our changes have size $\gg_F\varphi(s)$.
This proves \eqref{eq:orbits}.

\subsect{The sum for a pair of labels}
Translation in time preserves the law and shifts all the
valuations together. Equivalently we can average over a
common translation before computing any correlation. Thus
\[
  \E(f_j\ov{f_{j'}})=\sum_\chi\Lambda(\chi)\chi(j-j').
\]
Put $J_0=|J|$. In $\E A_\xi\ov{A_{\xi'}}$, centering
subtracts $J_0^2\Lambda_1/l_1^2$ from the uncentered
pair. Indeed $\E f_j\ov{\overline f}=\E|\overline f|^2
=\Lambda_1$, and the position of each label is uniform,
independently of the observations outside $l$. A constant
observation can still contribute when $J_0$ is not a
multiple of $l_1$.

For a character of order $s$, its contribution to the
uncentered pair apart from $\Lambda(\chi)$ is
\begin{equation}\label{eq:tent}
   \frac1{l_1\varphi(P)}
     \sum_{\substack{b'\in\Z\\(b',P)=1}}
          (|J|-(l_1/P)|b'|)_+\,\chi((l_1/P)b').
\end{equation}
This follows from \eqref{eq:distance} by counting pairs at
each difference, with $y_+=\max(y,0)$. For the same label
the formula holds with $P=1$.

Expand the coprimality in \eqref{eq:tent} over $b_0\mid P$
and set $\Delta_0=l_1 b_0/P$. Each step is prime to $s$.
For $\chi(j)=e_s(aj)$ the new sum is
\begin{equation}\label{eq:grid}
   \sum_{n\in\Z} (|J|-\Delta_0|n|)_+ e_s(a\Delta_0 n)
        =\sum_{b'\bmod\Delta_0}
           \left|\sum_{\substack{j\in J\\j\equiv b'\bmod\Delta_0}}
                       e_s(aj)\right|^2 .
\end{equation}
The right side is nonnegative. For $s>1$ its sum over
units $a\bmod s$ is at most $s|J|$. For each progression remove complete periods,
which sum to zero since $s>1$, and use Parseval over all
frequencies on the remaining terms, distinct modulo $s$.
The bound also applies if $|J|<\Delta_0$.

It remains to treat $s=1$. Subtract $J_0^2/\Delta_0$
from each kernel in \eqref{eq:grid}, since
\[
  \frac1{l_1\varphi(P)}
        \sum_{b_0\mid P}\frac{\mu(b_0)}{\Delta_0}
                                 =\frac1{l_1^2}.
\]
Write $n_b=\#\{j\in J:j\equiv b\bmod\Delta_0\}$ and
let $r_0$ be the remainder of $J_0$ modulo $\Delta_0$.
As the $n_b$ take at most two consecutive values,
\[
    \sum_{b\bmod\Delta_0} n_b^2-\frac{J_0^2}{\Delta_0}
       =\sum_{b\bmod\Delta_0}\left(n_b-\frac{J_0}{\Delta_0}\right)^2
       =r_0(1-r_0/\Delta_0)\le J_0 .
\]
Thus the same bound $s|J|$ applies to the centered term
when $s=1$. Combining these estimates with \eqref{eq:orbits}
and using $\sum_{b_0\mid P}|\mu(b_0)|\le\tau(P)$ gives
\[
    |\E A_\xi\ov{A_{\xi'}}|
       \ll_F \frac{|J|}{l_1}\frac{\tau(P)}{\varphi(P)}
                             \sum_{s\mid N}\frac{s}{\varphi(s)}\Lambda_s .
\]
For each first label,
\[
   \sum_{\xi'}\frac{\tau(P)}{\varphi(P)}
      =\prod_{p^\nu\parallel l_1}
          \left(1+\frac{\nu+1}{p^{\nu-1}(p-1)}\right)
      \le J_l^*.
\]

\subsect{The cost of restricting to primitive frequencies}
Let $\Pi_p$ average the coordinate of the time variable at
$p$ in the Chinese remainder decomposition of $\Z/N\Z$,
with the other coordinates fixed. At each realization of
the local data this is an orthogonal projection for the
normalized counting norm $\norm{\cdot}_2$ on times.
Parseval gives for any subset $\cA$ of the primes of $N$
\begin{equation}\label{eq:project}
       \sum_{\substack{s\mid N\\p\mid s\ (p\in\cA)}}\Lambda_s
                  =\E\norm{\prod_{p\in\cA}(1-\Pi_p) f}_2^2 .
\end{equation}
Here a character survives exactly when it is nonconstant at
each of these primes.

Let $R_p$ instead set the \emph{observed valuation} at $p$
to zero in the input of the function $f$. Before applying
the projections replace $f$ by
$\prod_{p\in\cA}(1-R_p)f$. Every added term is independent
of at least one of the indicated time coordinates, so the
projection in \eqref{eq:project} is unchanged. The new
function vanishes at $j$ unless every $\nu_p(j)$ for
$p\in\cA$ is positive, and has modulus at most
$2^{|\cA|}G(D_0(j))$ by monotonicity of $G$. The projections
are contractions. By stationarity \eqref{eq:project} is at most
\[
      4^{|\cA|}\E\left[G(D_0(0))^2
                       \prod_{p\in\cA}\ind_{\nu_p(0)>0}\right].
\]
Finally expand $s/\varphi(s)=\prod_{p\mid s}(1+1/(p-1))$
and apply this bound to each subset. We obtain
\begin{equation}\label{eq:weightcost}
          \sum_{s\mid N}\frac{s}{\varphi(s)}\Lambda_s
                  \le \E[\cW_0 G(D_0(0))^2].
\end{equation}
Together with the sum over labels this proves \eqref{eq:pair}.
\end{proof}

\section{Completion of the upper bound}\label{sec:upper}

\subsect{Truncating the row}
For $l,o,H$ as in Section~\ref{sec:division} put
\[
  H'=H/o,
  \qquad T'=(R H'M_u)^{1/u},\qquad f_j=Y_j\ind_{Z_j\le T'}.
\]
We have $R\le L^{100r}$, $T'\le L^{100}$. A truncation level below
one is allowed, giving $f_j=0$. In the model let
$A_\xi$ be as in Lemma~\ref{lem:pair}, so their sum is
the centered truncated expression for \eqref{eq:row} after
rounding. The expected cost of the removed terms, including
their time average, is
\begin{equation}\label{eq:discard}
  \E\left(\sum_{j\in J} B_{l_1}(\gamma,j)
            Z_j\ind_{Z_j>T'}+\frac{|J|R}{l_1}
                     \av_j Z_j\ind_{Z_j>T'}\right)
                    \ll R H'(T')^{1-u} M_u
\end{equation}
by independence of the positions, $|J|/l_1\ll H'$ and
Lemma~\ref{lem:concentration}.

Apply Lemma~\ref{lem:pair} with $G(z)=\min(z,T')$, which
works on all valuation vectors since $|Y_j|\le Z_j\le D_0(j)$.
Lemma~\ref{lem:concentration} gives
\begin{equation}\label{eq:A}
    \E\left|\sum_\xi A_\xi\right|^2
       \ll_F R H' J_l^* (T')^{2-u}M_u .
\end{equation}

Apply Lemma~\ref{lem:transfer} separately to the nonnegative
tests on the left of \eqref{eq:discard} and \eqref{eq:A},
and to the count of matrices. Indeed on fixing the class at
$l_1$ there are $O(R(1+H'))$ selected times, and the square
expands into tests of at most two times including time
averages. Each coefficient of a reference may be implemented
by repetition with coefficients of modulus at most one.
The bounds on the number and sizes of terms in that lemma
follow from $R\le L^{100r}$ and $H\le2 L^{10}$.
Use Cauchy--Schwarz on the integral matrices for the
truncated term. The errors in the transfer may here be taken
$O(XL^{-A_2})$ for any fixed $A_2$ in place of $O(XL^{-20})$,
by its proof, so their square roots also suffice. More
explicitly, sum Cauchy--Schwarz separately for the products
involving errors, using total volumes $O(X L^{O(1)})$ and
the polynomial bounds in $L$ on the moments. The main terms
on a cube have a common factor $\cV g(h)V_y$. The total
volume at fixed $l$ is $O(M/l)$.

After division by $X$, the bound at fixed $H,v',l,o,h$,
apart from the summable errors, is therefore
\begin{equation}\label{eq:costedge}
 \ll_F\frac{g(h)V_y}{l}
  \left(\frac{\sqrt{J_l^*}(RHM_u/o)^{1/u}}{H}
       +\frac{RB}{loH}\right).
\end{equation}
The first term includes \eqref{eq:discard} since $J_l^*\ge1$
and $R H'M_u=(T')^u$. The second is the rounding in
\eqref{eq:row}.

\subsect{Summing the small prime factors}
For the first term sum over $o$ supported on primes of $l$.
We obtain
\begin{equation}\label{eq:eulerl}
        \sum_l\frac{\sqrt{J_l^*} R^{1/u}}l\prod_{p\mid l}(1-p^{-1/u})^{-1}
                            \ll (\log y)^x .
\end{equation}
Indeed, even on extending to all $l$ supported on $\cP(y)$,
the Euler factors are $1+2^{1/u}/p+O(p^{-1-1/u})$.
The factor $\sqrt{J_l^*}$ changes the local factors by
$O(1/p^2)$ and is included here. For the second term use
$\sum_l Rl^{-2}\prod_{p\mid l}(1-1/p)^{-1}\ll 1$.
Both estimates persist on inserting $l^{1/\log y}$,
as in Section~\ref{sec:division}.

It follows from \eqref{eq:lq} and \eqref{eq:eulerl} that
the first term contributes
\[
                 \ll L^{x-1}(v')^{1-x} H^{1/u-1} M_u^{1/u}
\]
at the first choice of $v'$. For every later choice we gain
$O(\exp(-c_7\eta v'))$ on this bound by \eqref{eq:late}
and \eqref{eq:later}. The same gain applies in summing the
rounding term. We may sum over $v'$ at bounded cost.
The $H$ run geometrically from $L^t$ and $1/u-1$ is bounded away from zero,
giving the factor $O(L^{-t(1-1/u)})$ for the first term.
The rounding term costs $\ll_F B L^{-1-t}$ after summation.
This is absorbed by $A_t(B)$ since $(2^u-1)/u\ge1$ and
$K_u\ll1+\sqrt{\ell}$. This proves \eqref{eq:edge}.

\section{Finding a large group of columns in a row}\label{sec:rare}

We retain the full range of Theorem~\ref{th:row} and the
notation of \eqref{eq:Mu}. We verify the elementary facts
about the minimizer in Section~\ref{sec:signs}.

Put $W=L^t$, so $Y=X/W$, and use $v'=v_0$,
$y=X^{1/v_0}$. We count rows with
\[
                        0.56Y<m\le0.61Y .
\]
Our construction will use all integers $j_0$ with
$|j_0-x\ell|\le\sqrt\ell$. For each of these, take $l$
a product of $j_0$ distinct primes of $\cP(y)$ above a
sufficiently large fixed $P_1$, subject to
\begin{equation}\label{eq:goodl}
               l\le X^\eta,\qquad
               \sum_{p\mid l}\frac1p\le1.
\end{equation}
For each $j_0$ separately we have
\begin{equation}\label{eq:harmonic}
                     \sum_l\frac1l\gg \frac{(\ell/2)^{j_0}}{j_0!}.
\end{equation}
To see this take $j_0$ independent draws with weights
proportional to $1/p$ on the indicated primes. Their
normalizing sum is $\ell/2+O_{F,v_0,P_1}(1)$.
The collision probability and the expected sum of the
reciprocals drawn are $O(\sum_{n>P_1}n^{-2})$.
The expected log product is $O_F(L/v_0)$, by \eqref{eq:mert}.
With $P_1,v_0$ large enough, Markov's inequality leaves
positive probability. Divide by $j_0!$ to get
\eqref{eq:harmonic}.

\subsect{A box giving distinct rows}
Use $Q=[1,b,ac]$ and matrices congruent to the identity
modulo $2a$, so \eqref{eq:bad} holds. There is an inner
box of volume $\gg_F Y/l$ in Lemma~\ref{lem:box} giving
\[
 q=Q(v),\qquad 0.56Y<lq\le0.61Y,\qquad
                   0\le n_0=n_\gamma<q.
\]
Indeed take $t_1$ near $\sqrt{0.58Y/l}$, $u_1$ near zero
and $h_1$ near $a\sqrt{0.58Y/l}/3$, each in an interval
of length a sufficiently small fixed multiple of $\sqrt{Y/l}$.
Use \eqref{eq:crossreal} to check the last restriction.
Impose \eqref{eq:avoid}. The number of matrices in this box
giving a fixed $m=lq$ is bounded independently of $X$.
In fact $\rho(q)\ll_{F,v_0}1$ since $q$ avoids all split
primes below $y$ and has a root. There are boundedly many
primes above $y$ and the bad prime powers have bounded root
counts. For the same $q,n_0$ two matrices transform $Q$
to the same form by \eqref{eq:rep}, and hence differ by a
proper integral automorphism of $Q$. For definite $Q$ this
group is finite. For indefinite $Q$ write $Q$ as a product
of two independent real linear forms. Each factor on the
first column is $O_F(\sqrt{Y/l})$ and their product is
$\asymp Y/l$. The automorphism scales the two factors by
reciprocal constants, both bounded by the preceding estimates
(the interchange has determinant $-1$). The integral
automorphism therefore lies in a bounded set. Finally,
different $l$ give disjoint rows since $l=l_y(m)$.

Use the integers in the interval
\begin{equation}\label{eq:Jrare}
                       1.8Wl\le j<3.2Wl .
\end{equation}
Every $n_0+qj$ here is in $I$, since $1.8(0.56)>1$ and
$3.2(0.61)<2$, and $q=o(X)$ uniformly by $l\to\infty$.
Denote this interval of times by $J$. Its length in integers
is $(1.4+o(1))Wl$. Each of the $R=2^{j_0}$ positions modulo
$l$ has $\asymp W$ representatives in $J$.

\subsect{How many prime factors to keep}
For this $l$ put
\begin{equation}\label{eq:krare}
 \begin{split}
      k_0&=\left\lfloor\frac{\log(R W M_u)}{u r}\right\rfloor,\qquad
      k_*=\begin{cases}
           k_0 & (u<2),\\
           \min(k_0,\lfloor4\log B\rfloor)&(u=2),
           \end{cases}\\
      D_1&=2^{k_*},\qquad
      n_*=\left\lceil\frac{\sqrt{\log B}}{K_u}\right\rceil .
 \end{split}
\end{equation}
We keep every integer $k$ with $k_*-n_*<k\le k_*$. Throughout
this range
\begin{equation}\label{eq:kband}
       k=2^u\log B+O(\sqrt{\log B}),\qquad
       (2-u)n_*\ll1,\qquad D_1^u\le RW M_u .
\end{equation}
Indeed,
\[
    u r k_0=(r x+t)\ell+(2^u-1)\log B-\log K_u+O(\sqrt\ell).
\]
If $u<2$ then $\log B\gg\ell$, so \eqref{eq:saddle} gives
$k_0=2^u\log B+O(\sqrt{\log B})$.
For $u=2$ we have $\delta\le\delta_2(t)$, hence
$k_0\ge4\log B-O(\sqrt\ell)$. This suffices if
$\log B\ge\ell/10$. For $\log B<\ell/10$ the same formula
gives $k_0\ge4\log B$ for large $X$. This proves
\eqref{eq:kband}, since $n_*=O(\sqrt{\log B})$.

\subsect{The weight of a success}
Fix a sufficiently small $\theta>0$ with $\theta<1/8$.
Use the sets
\begin{align*}
 \cS_l&=\{p\in\cP(y):p\nmid l,\ P_1<p\le e^{\theta B}\},\\
 \cT_l&=\{p\in\cP(y):p\nmid l,\ W e^{2B/3}<p\le W e^{3B/4}\}.
\end{align*}
At a time $j$ call it a success of index $k$ if
$Q(z+ajv)/a$ has exactly $k$ distinct prime divisors in
$\cS_l$, their product is $\le e^{B/8}$, and it has at
least one prime divisor in $\cT_l$. Write $f_j=4^k$ for
a success of a retained index and $f_j=0$ otherwise.
This test uses only observations outside $l$ at good primes
below $D_*$. The probability $\pi_{l,k}$ of a success of
index $k$ in the model is also the time mean of its indicator
for each matrix. Indeed exactly two classes are admitted at
each of these primes, so both averages give the product law
with probabilities $2/p$.

We have uniformly
\begin{equation}\label{eq:success}
              \pi_{l,k}\asymp_F\frac{B^{2^u-1}}{2^{uk}\sqrt{\log B}} .
\end{equation}
The probability for the second group alone is bounded below
by a positive constant. Its sum of probabilities is
\[
          \log\left(\frac{\log W+3B/4}{\log W+2B/3}\right)+o(1)
\]
by the prime number theorem in fixed progressions, since
at most $O(j_0 e^{-2B/3})$ is removed by $l$. Use
$\log W\le\ell\le B$. For the first group put
\[
       s_p=\frac{2}{p-2},\qquad S_0=\sum_{p\in\cS_l}s_p
                         =\log B+O_F(1)
\]
using \eqref{eq:goodl}. The probability for that group is
$\prod_{p\in\cS_l}(1-2/p)$ times $S_0^k/k!$ times the
probability that $k$ independent draws with weights $s_p/S_0$
are distinct and have product at most $e^{B/8}$.
The collision cost is $O(\sum_{n>P_1}n^{-2})$ since $k/S_0$
is bounded, and the expected logarithm of the product is
$O_F(\theta B)$ by \eqref{eq:mert}. Choosing $\theta$ small
and $P_1$ large gives a lower bound by a positive constant.
The resulting probability is comparable to $e^{-S_0}S_0^k/k!$.
By Stirling's formula and \eqref{eq:kband} the mass at $k$
for a Poisson variable of mean $2^u S_0$ is
$\asymp1/\sqrt{\log B}$. Changing back to mean $S_0$
multiplies this by $\exp((2^u-1)S_0)2^{-uk}$.
This proves \eqref{eq:success}.

\subsect{Collecting the successes}
Since $n_*\asymp\sqrt{\log B}/K_u$ and
$2^{(2-u)k}\asymp D_1^{2-u}$ throughout the chosen band,
\begin{equation}\label{eq:fmean}
     \overline f=\E f_j=\sum_{k_*-n_*<k\le k_*}4^k\pi_{l,k}
                         \asymp_F D_1^{2-u}M_u .
\end{equation}
Put $\cZ=\sum_{j\in J}B_l(\gamma,j) f_j$.
Its mean is $(R|J|/l)\overline f\asymp_F R W D_1^{2-u}M_u$.
We claim
\begin{equation}\label{eq:success2}
                             \E\cZ^2\ll_F (\E\cZ)^2 .
\end{equation}
Use Lemma~\ref{lem:pair} with $l_1=l$ on the good primes
and $G(z)=\min(z,D_1)^2$. Indeed each success of index
$k$ gives at least $2^k$ divisors, even if other primes are
ignored. We have $J_l^*\ll1$ by \eqref{eq:goodl}. Since
$\overline f$ is deterministic, Lemma~\ref{lem:concentration}
gives
\[
  \E|\cZ-\E\cZ|^2
       \ll_F RW D_1^2\,\E[\cW_0\min(D_0(0),D_1)^2]
       \ll_F RW D_1^{4-u} M_u
       \le (RW D_1^{2-u} M_u)^2
\]
by \eqref{eq:kband}. This proves \eqref{eq:success2}.

Apply Lemma~\ref{lem:transfer} on the inner box to the
nonnegative tests $1,\cZ,\cZ^2$. The size limits hold
by \eqref{eq:kband} and $R\le L^{100r}$.
The integral sum of $\cZ$ is $\gg_F(Y/l)V_y\E\cZ$ and
there are $O_F((Y/l)V_y)$ matrices. Thus the terms below
a sufficiently small constant times $\E\cZ$ contribute
at most half the sum. Cauchy--Schwarz on the other terms,
using the transferred second moment, gives
$\gg_F(Y/l)V_y$ matrices with
\begin{equation}\label{eq:hits}
                         \cZ\gg_F RW D_1^{2-u} M_u .
\end{equation}
By bounded multiplicity there are this many distinct rows
for $l$. Keep one such matrix per row.

\section{Choosing the signs and locating the threshold}\label{sec:signs}

For each good split prime $p\in(W e^{2B/3},W e^{3B/4}]$ take
an independent uniform random sign $\epsilon_p$. Put
$\beta_d=\epsilon_p$ for
\[
  d=p d',\qquad d'\le e^{B/8}\ \text{squarefree},\qquad
           p'\mid d'\ \Longrightarrow\
              p'\in\cP(e^{\theta B}),\quad p'>P_1 ,
\]
where the displayed implication concerns prime factors.
Put $\beta_d=0$ elsewhere. The distinguished prime $p$ is
unique. The rule uses neither $l$ nor $j_0$. These columns
satisfy $d\le W e^{7B/8}<Y$, so their whole rectangle with
the selected rows is inside the product limit.

Fix a row of \eqref{eq:hits}. For each success with
$B_l(\gamma,j)=1$ choose a prime $p$ witnessing it in
$\cT_l$. The corresponding $n$ has $F(n)/m$ divisible by $p$
times each of the $2^{k(j)}$ subproducts of its $k(j)$ primes
in $\cS_l$. In the row sum $\sum_d\beta_d E(md)=\sum_p a_p\epsilon_p$
the actual count contributing to $a_p$ is therefore at least
$\sum_{j\text{ assigned to }p} 2^{k(j)}$. Indeed we kept just
one matrix for the row, so distinct times give distinct $n$.
All the reference terms at this $p$ cost
\[
      \ll \frac{X_I}m\,\frac{w(m)}p
                \sum_{d'\le e^{B/8}}\frac{w(d')}{d'}
            \ll_{F,v_0} R B e^{-2B/3}=o(1).
\]
Here $w(q)\ll_{F,v_0}1$ as for $\rho(q)$.
For $B\le L^{1/10}$ we have $u=2$ and
$R=L^{r/\sqrt2+o(1)}$, so $B\ge\ell$ suffices for the
last estimate. For larger $B$ it follows at once.

It follows that $\sum_p a_p^2\gg\cZ$, even if many successes
share a prime. By H\"older between the first and fourth
moments and the fourth moment bound $3(\sum_p a_p^2)^2$,
\begin{align*}
 \E_{\epsilon}\left|\sum_p a_p\epsilon_p\right|
    &\ge\frac1{\sqrt3}\left(\sum_p a_p^2\right)^{1/2}\\
    &\gg_F (RW D_1^{2-u}M_u)^{1/2}
                        \asymp (RW M_u)^{1/u}.
\end{align*}
For the last comparison use $D_1\asymp(RW M_u)^{1/u}$
if $u<2$, and the zero exponent of $D_1$ otherwise.
This explains the choice of the whole band of $k$ in
\eqref{eq:kband}. At $u=2$ each of its
$\asymp\sqrt{\log B}$ indices supplies a comparable share
of the second moment in the signs.

Some common choice of the column signs makes the sum of
the absolute row sums at least its lower bound in expectation.
Use the sign of each row sum for $\alpha_m$. After dividing
by $X$, using \eqref{eq:harmonic} and $V_y\asymp_F 1/L$,
this gives
\begin{align}
  \cN_{\rm row}(Y,B)&\gg_F L^{-1-t}(W M_u)^{1/u}
      \sum_{|j_0-x\ell|\le\sqrt\ell}
               2^{j_0/u}\frac{(\ell/2)^{j_0}}{j_0!}
       \notag\\
           &\gg_F L^{x-1-t(1-1/u)} M_u^{1/u}=A_t(B).             \label{eq:lower}
\end{align}
Indeed the sum divided by $\exp(x\ell)$ is a Poisson
probability bounded below by an absolute positive constant,
by Stirling's formula.

The row and column supports are disjoint. Give all unused
indices the sign one, and multiply the row signs by $\sigma$
and the column signs by $\tau'$, independently uniform in
$\{-1,1\}$. Use this single sequence on both indices.
The expectation of the full quadratic sum times $\sigma\tau'$
is twice the chosen rectangle by symmetry. For the restriction
to $m>Y_0$ it is the rectangle itself, since all its column
indices are less than $Y_0$. Thus one of the four sign
choices suffices in each case. The argument applies unchanged
if the product limit is increased with the individual limits
held fixed. This proves Theorem~\ref{th:row}.

\subsect{Comparing the exponents}
We have
\[
        u^2\,\partial_u g_t(\delta,u)
                       =\delta I_0(2^u)-t-r 2^{1/u-1}.
\]
The right side increases strictly with $u$, is negative at
$1$ for $\delta\le1$, and at $2$ has the sign of
$\delta-\delta_2(t)$. This proves the assertion about the
minimizer in \eqref{eq:gamma}. The slopes
$(2^u-1)/u$ in $\delta$ belong to $[1,3/2]$. Thus
$\gamma_t$ is continuous, strictly increasing with a unique
zero, given by \eqref{eq:threshold}.

Restrict to $0\le t\le7/500$. At $\delta_2(t)$ the value
\[
          1/\sqrt2-1+3\delta_2(t)/2-t/2
\]
is negative even at $t=7/500$ where it is largest.
At $\delta=1/5$ the minimum decreases with $t$. For
$t=7/500$ the minimizer is in $(1.99,2)$ since
the displayed derivative numerator is negative at $1.99$
and positive at $2$. On this interval its positive part
is less than $0.005$. Hence
\[
       \gamma_t(1/5)
        \ge 1/\sqrt2-1+3/10-7/1000-0.01(0.005)/(1.99)^2>0.
\]
In particular $\delta_2(t)<\delta_c(t)<1/5$.
For the numerical bounds following Theorem~\ref{th:threshold},
one may bisect in $u$ on $[1,2]$, comparing
$(t+r 2^{1/u-1})/I_0(2^u)$ with the quotient in
\eqref{eq:threshold}. Their difference has the sign of the
derivative of that quotient, by implicit differentiation of
$g_t=0$. Each zero is a strict downward crossing since the
first function decreases with strictly negative derivative.
The accompanying program gives rational bounds by this procedure.

For $\delta\le1/5$ we have $(5\delta-1)/2<\gamma_t(\delta)$
with a uniform margin, since the difference of the left and
right sides is increasing and is bounded away from zero at
$1/5$. Therefore $B^{5/2}/\sqrt L$ is absorbed by $A_t(B)$
in \eqref{eq:double}. This proves Theorem~\ref{th:window}.

For \eqref{eq:fixed} take
$\delta=\delta_0+\lambda(\log\ell)/\ell$. The margin just
proved persists even when this is slightly above $1/5$.
Near $\delta_0>\delta_2(t)$ the minimizer is smooth by
\eqref{eq:saddle} and is bounded away from $2$. Thus
$K_u\asymp\sqrt\ell$, and stationarity gives
\[
        \gamma_t(\delta)=\gamma_t(\delta_0)
        +\frac{2^{u_*}-1}{u_*}(\delta-\delta_0)
        +O_{t,\delta_0}((\delta-\delta_0)^2).
\]
Also $(1/u-1/u_*)\log\ell=o(1)$. This gives \eqref{eq:fixed}.
Finally for fixed $0<\delta\le1/5$ use \eqref{eq:asymp}
at $B=L^\delta$, noting that $K_u\to\infty$ at
$\delta=\delta_c(t)$. For $\delta>1/5$ use the rectangle
at $\delta=1/5$ and the same sign argument. This proves
Theorem~\ref{th:threshold}.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, drafting, literature
search, internal reviews, programming and formalization.
No part is claimed to have been verified and understood by a human.
The file \texttt{Cutnorm.lean} uses Lean~4.35.0 and Mathlib
\href{https://github.com/leanprover-community/mathlib4/tree/56a005855ea17e0b0958f73ec801ae140b0a1679}{\texttt{56a005855ea1}}.
It checks finite identities and the weighted projection
inequality of Section~\ref{sec:two} under orthogonality,
translation and support hypotheses
(\texttt{via\_translations}). The program
\texttt{cutnorm\_checks.py} tests finite examples, including
the variance bound and the numerical threshold brackets.
The checks do not cover the asymptotic arguments.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup

\end{document}